\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{hyperref}
\usepackage{amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.48em}{}{}
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\renewcommand{\afterProceedingsSpace}{\vskip 12pt}
\renewcommand{\afterTitleSpace}{\vskip 15pt}
\renewcommand{\afterRuleSpace}{\vskip 12pt}
\renewcommand{\afterAuthorSpace}{\vskip 15pt}
\renewcommand{\afterAffiliationSpace}{}
\renewcommand{\afterEmailSpace}{}
\renewcommand{\afterAbstractSpace}{\vskip 13pt}
\renewcommand{\afterKeywordsSpace}{\vskip 13pt}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\toccontinuoustrue
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0},
  bookmarksdepth=2,
  pdftitle={Generalized Macdonald Operators at Rational Slopes and Hessenberg Varieties},
  pdfauthor={Wentao Zeng},
  pdfkeywords={generalized Macdonald functions, plane partitions, Jordan blocks, Pieri rules, Hessenberg varieties, chromatic symmetric functions}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\emp}{\varnothing}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\rank}{rank}
\allowdisplaybreaks[2]
\title{Generalized Macdonald Operators at\\Rational Slopes and Hessenberg Varieties}
\author{Wentao Zeng}
\newcommand{\uu}{\boldsymbol u}
\newcommand{\zz}{\boldsymbol z}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Y}{\mathcal Y}
\newcommand{\TT}{\mathbb T}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\gb}[2]{\genfrac[]{0pt}{}{#1}{#2}_z}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gr}{Gr}
\newcommand{\T}{\mathcal T}
\newcommand{\mm}{\mathfrak m}
\newcommand{\cC}{\mathcal C}
\newcommand{\ee}{\boldsymbol e}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ch}{ch}
\newcommand{\J}{\mathcal J}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathsf E}
\newcommand{\V}{\mathsf N}
\keywords{generalized Macdonald functions, plane partitions, Jordan blocks,\\Pieri rules, Hessenberg varieties, chromatic symmetric functions}
\abstract{We determine the joint generalized eigenspaces of the Macdonald box moments at $q=h^b$, $t=h^a$, where $0<h<1$ and $a,b$ are distinct coprime positive integers. For arbitrary nonzero spectral weights we separate the local summands that share a projected box multiset and describe all moments on the reduction of a free graded module. For two layers the endpoint constraint on the projected boundaries gives the multiplicity of each family of Jordan chains. At equal weights, when the projected multiset determines a unique plane partition, we realize the moments on a smooth projective variety obtained by imposing additional incidence conditions on the fixed components studied by Buryak. For single rows this identification transfers the known Hessenberg character formula to the multiplicity spaces of the chains. A common addable weight gives a Grassmannian factor for the full moment action even on certain fibres shared by several plane partitions. The first shared fibre for $L\ge2$ occurs in degree $(a+1)(b+1)$ and has $L$ blocks of length $L$.}
\begin{document}
\maketitle

\section{Introduction}

How can a relation between $q$ and $t$ change the lengths of Jordan chains while leaving the joint multiplicity fixed? Permute the three rows $(2),(1),\emp$ among three layers of equal spectral weight one. For real $0<q,t<1$ the six labels have first eigenvalue $2+q$. Within this joint fibre the chains have lengths $4,2$ when $t\ne q,q^2$. At $t=q^2$ the lengths become $3,1,1,1$. At $t=q$ the product Schur basis diagonalizes the Hamiltonian. The first change comes from the two adjacent boxes in the difference of the longest and shortest rows.

A second effect occurs when different plane partitions give the same joint eigenvalues. At $t=q^2$ and two equal weights the six labels
\begin{equation}\label{1.1}
 ((4,4),\emp),\quad ((4,2),(2)),\quad ((4),(2,2))
 \quad\text{and their reversals}
\end{equation}
have the same multiset of box weights. All six eigenvectors survive. The fibre containing $((3,3),\emp)$ has four labels and only two independent eigenvectors. We give a rule for both effects by separating the parts of two Young diagram boundaries that can be exchanged independently from those whose exchange changes the endpoints.

We take
\begin{equation}\label{1.2}
 q=h^b,\quad t=h^a,\quad 0<h<1,\quad
 a,b\in\Z_{>0},\quad \gcd(a,b)=1,\quad a\ne b,\quad s=t^{-1},\quad r=t/q .
\end{equation}
For $L\ge1$ alphabets let $p_{i,k}$ denote the power sums of degree $k$ and $\partial_{i,k}$ their derivatives. Work over $\C$ in total degree $n\ge0$ with the vertex normalization~\cite{FOS,BCS}
\begin{align}
 V_i(x)&=\exp\left(\sum_{k\ge1}\frac{1-s^k}{k}
 \left(p_{i,k}+(1-r^k)\sum_{l<i}p_{l,k}\right)x^k\right)
 \exp\left(\sum_{k\ge1}(q^k-1)\partial_{i,k}x^{-k}\right),\notag\\
 H&=\sum_{i=1}^L u_i\frac{1-\ct_x V_i(x)}{(1-q)(1-s)} .
 \label{1.3}
\end{align}
At independent $u_i$, the monic generalized Macdonald functions $G_T$ of $T=(\lambda^1,\ldots,\lambda^L)$, $\sum_i|\lambda^i|=n$, satisfy
\begin{equation}\label{1.4}
 H_kG_T=\left(\sum_{i=1}^L\sum_{p\in\lambda^i}(u_i\chi_p)^k\right)G_T,
 \qquad \chi_{(x,y)}=q^xs^y,\qquad H_1=H .
\end{equation}
Here $k\ge1$ and the site $(x,y)$ is in column $x+1$ and row $y+1$. The moments are polynomial in the $u_i$, including at \eqref{1.2}. Section~3 constructs them without dividing by a difference of spectral weights. We use the joint eigenvalues to define $G_T$ whenever the first moment alone fails to separate the labels.

Fix nonzero spectral weights $U_i$. For the local deformation and the groups of layers write
\begin{equation}\label{1.5}
 u_i=U_i(1+z_i),\qquad U_i=\tau_g h^{o_i},\qquad o_i\in\Z ,
\end{equation}
with one representative $\tau_g$ per coset modulo $h^\Z$. Let $\T$ be any nonempty fibre of the multiset of $U_i\chi_p$ and $C_k$ its $k$-th power sum. We seek the joint generalized eigenspace at $\zz=0$, including the moment actions. For $H$ alone one combines the answers from fibres with the same $C_1$.

The generic monic eigenvectors and their one-box coefficients are known from the tensor Fock representation~\cite{FOS,BCS}. For the geometric realization of the higher-level Hamiltonian at independent parameters see also~\cite{Mick}. The Kac determinant~\cite{KacO} detects singular parameters. To calculate the nilpotent part we must compare the poles of the eigenvectors with the zeros of the one-box coefficients at the same divisor. We work throughout on the full tensor product. Plane partitions here count the occupations of sites across the layers. In representations with nested layers~\cite{FJMM,Zen} the space of states itself is different.

For algebraically independent $q,t$, the two-layer excursions and their pole orders are studied in~\cite{ZDen}, and the module of polynomial tuples for arbitrary spectral weights in~\cite{ZRes}. At \eqref{1.2}, sites separated by $(a,b)$ acquire the same weight. Several different exchanges can then lie over a single spectral divisor. The examples above show why specializing a list of generic Jordan lengths misses the change of rank. Our first task is to separate the summands over that divisor while keeping the action of every $H_k$.

Jordan filtrations on weight spaces of quantum affine standard modules have been related to the cohomology of Grassmannians and quiver varieties~\cite{YZ,Zeg}. In the present horizontal Fock representation we must identify the actual multiplier for $H-C_1$ and determine which directions of the ambient flag variety survive the rational specialization.

\subsection{The two-layer rule}

In each group project the southeast boundary of $\lambda^i$, oriented right and up, by
\begin{equation}\label{1.6}
 (x,y)\longmapsto d=o_i+bx-ay .
\end{equation}
Include both straight tails. The projected walk has steps of lengths $b$ and $a$ respectively. A meeting of two walks is a common projected vertex. Between consecutive meetings omit portions with identical steps. In each remaining interval the two paths start in different directions. The interval is called balanced when they take the same number of right steps. Otherwise the excess of right steps of the later layer over the earlier one is $a$ or $-a$. Denote the numbers of the three types by $e,m_+,m_-$. Count only intervals between meetings. These numbers are determined by the two-layer multiset and the two weights.

\begin{theorem}\label{1}
For $L=2$ in one group put $M=\binom{m_++m_-}{m_+}$. Then $|\T|=M2^e$. At eigenvalue $C_1$ the blocks of $H$ on this fibre are
\begin{equation}\label{1.7}
 M\left(\binom ej-\binom e{j-1}\right)\ \text{blocks of length}\ e+1-2j ,
 \qquad 0\le j\le\lfloor e/2\rfloor .
\end{equation}
Here $\binom e{-1}=0$. The simultaneous eigenspace has dimension $M$, and the moment module is $M$ copies of the regular module of
$\C[y_1,\ldots,y_e]/(y_1^2,\ldots,y_e^2)$. For two different groups all joint fibres are singletons.
\end{theorem}

For \eqref{1.1} the only unequal portions are four intervals of length two. They compare one up step with two right steps. Thus $m_+=m_-=2$, $e=0$ and $M=6$. For $((3,3),\emp)$ the two unequal intervals of length two enclose a balanced one. The answer is $M=2$, $e=1$. This explains why extra labels can appear with no increase at all in the longest chain. The factor $M$ counts distinct summands with the same joint eigenvalues. The binomial differences in~\eqref{1.7} are the usual primitive multiplicities for a tensor product of two-dimensional $\mathfrak{sl}_2$-modules.

\subsection{Several layers}

For $i<j$ in one group fix the other layers in $\T$. Also fix which nonbalanced intervals have positive excess. For the pair under consideration, each of the $e$ balanced intervals can be oriented independently, giving a cube. Use the coordinate $\sigma_c=1$ if layer $i$ starts interval $c$ by going right, and $\sigma_c=0$ otherwise. For a cube let $T_0$ have all coordinates zero. Set $\Delta_{ij}=z_i-z_j$.

We use the Nekrasov factor~\cite{FOS,NYS}, with one-based indices $l,d$ in this formula alone,
\begin{equation}\label{1.8}
 N_{\lambda\mu}(v)=
 \prod_{(l,d)\in\lambda}(1-vq^{\lambda_l-d}t^{\mu'_d-l+1})
 \prod_{(l,d)\in\mu}(1-vq^{d-\mu_l-1}t^{l-\lambda'_d}).
\end{equation}
Let $D_{ij}(T)$ be the number of factors vanishing at $\zz=0$ in
\begin{equation}\label{1.9}
 N_{\lambda^j\lambda^i}\left(q u_j/(t u_i)\right),\qquad
 D(T)=\sum_{i<j}D_{ij}(T).
\end{equation}
For different groups $D_{ij}=0$. On the given cube set $m=D_{ij}(T_0)$. This includes cubes of dimension zero. In particular at equal weights $m=m_+=m_-$ as proved below.

With $S=\C[\zz]$, $\deg z_i=1$ and $\mm=(\zz)$, define the module $\J\subset S^\T$ by imposing on each cube the condition
\begin{equation}\label{1.10}
 f|_{\rm cube}\in\bigoplus_{J\subseteq\{1,\ldots,e\}}
 S\,\Delta_{ij}^{m+|J|}\prod_{c\in J}\sigma_c .
\end{equation}
The coefficients in this multilinear expansion are alternating sums on faces from $T_0$. For $m=0$ the congruences on an individual cube are the rank-one fixed point relations of H\"arterich~\cite{Har}, with the root replaced by $\Delta_{ij}$. Indeed the coefficient of $\prod_{c\in J}\sigma_c$ is the signed sum over the subsets of $J$, and must be divisible by $\Delta_{ij}^{|J|}$. In~\eqref{1.10} the common exponent $m$ can vary with the cube. The problem is to identify the different cubes in a single fibre and impose the conditions for every colour pair in the same normalization.

\begin{theorem}\label{2}
The module $\J$ is graded free over $S$ with one generator of degree $D(T)$ for every $T\in\T$. The joint generalized eigenspace is isomorphic to $\J/\mm\J$. The action of $H_k$ is induced before reduction by pointwise multiplication by
\begin{equation}\label{1.11}
 h_k(T)=\sum_{i=1}^L\sum_{p\in\lambda^i}
            (U_i\chi_p)^k(1+z_i)^k .
\end{equation}
At a generic point of the divisor $u_j/u_i=U_j/U_i$ in one group the exact pole order of $G_T$ equals the number of balanced intervals with $\sigma_c=0$ for this pair. The row dual to $G_T$ in the monic eigenbasis has pole order $\sum_c\sigma_c$. There are no spectral poles outside the divisors $u_j/u_i\in h^\Z$ in the torus.
\end{theorem}

In particular \eqref{1.10} determines the blocks by finite linear algebra. Put $J_d=\J_d$ and $V_d=J_d/\sum_i z_i J_{d-1}$ with $J_{-1}=0$. For $\ell=h_1-C_1$ set $R_k=\sum_d\rank(\ell^k:V_d\to V_{d+k})$. The number of length-$k$ blocks is $R_{k-1}-2R_k+R_{k+1}$. Only degrees through $\max_T D(T)$ are required. Setting $\zz=0$ on the ambient tuples would discard the positive generator degrees. The sum over layers in each homogeneous part of \eqref{1.11} must be formed before passing to the quotient. For instance on a one-box edge with equal weights, the tuple $(z_i,z_j)$ satisfies the edge congruence while $(z_i,0)$ need not.

\subsection{Equal weights and plane partitions}

At $U_i=1$ put $\pi_p=\#\{i:p\in\lambda^i\}$. Call $\pi$ isolated if its line sums along $bx-ay=d$ determine it among plane partitions of height at most $L$. For such an array the powers of $\Delta_{ij}$ common to a cube in \eqref{1.10} can be removed simultaneously. We construct the required diagonal change of coordinates in section~6. The remaining relations have a direct interpretation in terms of subspaces. Theorems~\ref{9} and~\ref{10} turn them into a block formula by hard Lefschetz. For single rows the subspaces form a regular semisimple Hessenberg variety~\cite{Tymo,Kiem}, and the known partial flag character formula~\cite{Kiem,SW,BC,Guay} applies to the multiplicity spaces through the transported action of section~8.

At equal weights we also treat the comparison case of irrational $\log t/\log q$, with $0<q,t<1$. For this case alone take $h=\exp(-1)$, $a=-\log t$, $b=-\log q$, $o_i=0$ and $\tau_g=1$. Projection is injective on lattice sites. All unequal intervals between meetings are balanced and every array is isolated. The two block rules and the pole counts at the equal-weight collision continue to hold, with the adjustments indicated below. Statements about integer rectangles and nontrivial periods always assume \eqref{1.2}.

A common addable weight gives a Grassmannian factor even on some fibres shared by several arrays. This determines the first such fibre in section~9. The last example in section~10 shows how to use \eqref{1.10} when the common powers vary from one label to another.

\section{The projected boundaries}

Under \eqref{1.2} choose integers $l_i,d_i$ with $bl_i-ad_i=o_i$. Translating the boundary by $(l_i,d_i)$ identifies the projection \eqref{1.6} with the linear function $bx-ay$ on a common plane. A different choice translates the path by a multiple of $v=(a,b)$. For irrational slope and equal weights take the original boundaries with no translation. Truncate each boundary between the local vertices $(0,N)$ and $(N,0)$ for $N$ larger than the diagram and the finite region of interest. Increasing $N$ further adds no unequal intervals. Write $\E$ for a right step and $\V$ for an up step.

\begin{lemma}\label{3}
In one group the multiset of closed-point box weights is equivalent to the combined multiset of projected directed edges, recording the steps and their starts. For two layers the possible decompositions are exactly the $2^e$ balanced choices and the $\binom{m_++m_-}{m_+}$ choices of positive intervals among the nonbalanced ones.
\end{lemma}
\begin{proof}
Subtract the empty diagrams. In the generating polynomial for starts of right edges, adding a box of projected exponent $d$ gives an increment $(X^{-a}-1)X^d$. The two steps $\V\E$ with middle vertex $d$ turn into $\E\V$ with middle vertex $d+b-a$. The change in the polynomial for starts of up edges is likewise determined by $d$. Since $X^{-a}-1$ is not a zero divisor this proves the equivalence. At irrational slope use finite sums of monomials $X^d$ with real exponents. The least exponent of a product is the sum of the least exponents, so cancellation is still valid. The symbol $X$ is formal, and the numerical weight $\tau_g h^d$ recovers $d$ uniquely within the group.

The common projected vertices are known from the edge multiset and the prescribed starts and ends. Between successive common vertices the two portions are forced up to interchange. A common first step already ends at a common vertex. Otherwise the two interior vertex lists are disjoint. Before the first meeting and after the last the assignments are forced by the prescribed tails, with coinciding tails immaterial.

At irrational slope a meeting is already a common vertex in the plane, so the two portions have the same displacement and can be interchanged independently. For rational slope we must also control the lifts. Interpolate each path linearly using the projection as parameter. For the earlier and later layers $i<j$ let
\begin{equation}\label{2.1}
 f(d)=\frac{x_j(d)-x_i(d)}a ,
\end{equation}
where $x$ denotes translated horizontal coordinate. Points at the same parameter differ by $f(d)v$. If $f(d)$ is integral, one path meets an integral translate of the other by $v$. Horizontal and vertical edges of the square grid meet at vertices or coincide, so on an unequal interval the open part has no integral value. The endpoint values are integral. Hence the changes can only be $0,1,-1$ and are exactly the excesses of right steps divided by $a$. On a balanced interval the path starting with $\E$ lies strictly farther to the right after the initial vertices are aligned. Call it the outer path.

Exchanging a balanced interval does not change either lifted endpoint. On a nonbalanced interval the two choices interchange the signs of the change in \eqref{2.1}. The prescribed end fixes their sum. Conversely any choice with this sum gives the required two horizontal endpoints since their sum is fixed by the edges. The projections then fix the vertical endpoints as well. The paths are monotone between their prescribed local endpoints and hence bound partitions. As the box weights are unchanged, their total size is still the given one. This proves the lemma also when there is at most one meeting.
\end{proof}

Figure~\ref{fig:1} shows the two possibilities in the examples of section~1. A balanced interval may start at a nonzero integral displacement, so its two portions need to be aligned before the boxes between them can be counted.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,x=0.64cm,y=1.02cm]
 \begin{scope}
  \draw[thin] (0,0)--(8.2,0) node[right] {$d$};
  \draw[thin,dashed] (0,1)--(8,1);
  \draw[thin,dashed] (0,2)--(8,2);
  \node[left] at (-.14,1) {\scriptsize $1$};
  \node[left] at (-.14,2) {\scriptsize $2$};
  \draw[thick] (0,0)--(4,2)--(8,0);
  \foreach \x/\y/\d in {0/0/{-4},2/1/{-2},4/2/0,6/1/2,8/0/4}{
    \draw[thin,dotted] (\x,0)--(\x,\y);
    \fill (\x,\y) circle[radius=1.7pt];
    \node[below] at (\x,0) {\scriptsize $\d$};
  }
  \node at (4,-.68) {$\big(\emp,(4,4)\big)$};
 \end{scope}
 \begin{scope}[shift={(10.40,0)}]
  \draw[thin] (0,0)--(7.2,0) node[right] {$d$};
  \draw[thin,dashed] (0,1)--(7,1);
  \draw[thin,dashed] (0,2)--(7,2);
  \node[left] at (-.14,1) {\scriptsize $1$};
  \node[left] at (-.14,2) {\scriptsize $2$};
  \draw[thick] (0,0)--(3,1.5)--(4,1.5)--(7,0);
  \foreach \x/\y/\d in {0/0/{-4},2/1/{-2},5/1/1,7/0/3}{
    \draw[thin,dotted] (\x,0)--(\x,\y);
    \fill (\x,\y) circle[radius=1.7pt];
    \node[below] at (\x,0) {\scriptsize $\d$};
  }
  \node at (3.5,-.68) {$\big(\emp,(3,3)\big)$};
 \end{scope}
\end{tikzpicture}
\caption{The displacement $f(d)$ at $t=q^2$ for the two examples of section~1. Dots mark projected meetings. The successive changes on the left are $1,1,-1,-1$. On the right they are $1,0,-1$, and the interval $[-2,1]$ can be exchanged independently.}
\label{fig:1}
\end{figure}

For a balanced interval $c=[k,l]$ align the endpoints of its two paths. The finite strip $E_c$ between them is the set of boxes gained in changing the inner path into the outer path. It is a nonempty connected skew shape. One way to see connectedness is to draw the two paths in their common bounding rectangle. A gap between successive nonempty rows of the difference, or failure of two successive rows to overlap, would give a common interior vertex. The original layers may see translates of this strip by multiples of $v$.

\begin{lemma}\label{4}
Each $E_c$ has distinct projected box exponents. If $d$ is one of these exponents then
\begin{equation}\label{2.2}
 k\le d-a,\qquad d+b\le l .
\end{equation}
For any layer path between the inner and outer boundaries, the only possible boundary vertex at projection $d$ is the upper left vertex of the indicated box. At $d+b-a$ the only possible vertex is its lower right vertex. With the axes used here these vertices differ by $(1,1)$.
\end{lemma}
\begin{proof}
At irrational slope the assertion about vertices follows by injectivity, and the bounds follow from the four vertices of the box. At rational slope, at every interior projected parameter, the closed region between the two aligned paths has width strictly less than one in units of $v$, by \eqref{2.1}. This also holds at the endpoints where the width is zero. Two lattice points of the region with the same projection would differ by an integral multiple of $v$. Thus they must coincide. The whole closed box belongs to the region. Its four vertices have projections $d-a,d,d+b-a,d+b$, proving all assertions.
\end{proof}

In particular different balanced intervals give disjoint sets of exponents. Their contributions to the change in the moments, for $T$ with signs $\sigma_c$, are
\begin{equation}\label{2.3}
 h_k(T)-h_k(T_0)=
 \sum_c \sigma_c\big((1+z_i)^k-(1+z_j)^k\big)
                 \sum_{d\in E_c}(\tau_g h^d)^k .
\end{equation}
In a sum over $d\in E_c$ we use the projected exponents of its boxes.

\subsection{Counting the factors in the normalization}

At a meeting write $R=x_i^{\rm loc}-x_j^{\rm loc}$ for the difference of the unshifted horizontal coordinates. It is constant across a balanced interval and changes by $a$ in absolute value across a nonbalanced one.

\begin{lemma}\label{5}
On the cube of $i<j$,
\begin{equation}\label{2.4}
 D_{ij}(T)=m+\sum_c\sigma_c .
\end{equation}
For equal spectral weights $m=m_+=m_-$.
\end{lemma}
\begin{proof}
For the first product of \eqref{1.8} a zero is a meeting at the starts of a right step of $i$ and an up step of $j$ with $R<0$. In fact the local vertices are
\[
 (d-1,(\lambda^i)'_d),\qquad (\lambda^j_l,l).
\]
Equality of projections is the vanishing condition and $d\le\lambda^j_l$ means $R<0$. For the second product a zero is a meeting at the ends of an up step of $i$ and a right step of $j$ with $R\ge0$. The vertices are
\[
 (\lambda^i_l,l-1),\qquad (d,(\lambda^j)'_d).
\]
In both descriptions the step positions determine the indices uniquely. On a balanced interval with the earlier layer outer exactly one of these two tests holds. With the later layer outer neither holds. All other portions on a fixed cube have the same steps and the same endpoint displacements, proving \eqref{2.4}.

At irrational slope the meetings have $R=0$ and all unequal intervals are balanced, giving $m=0$. At rational slope with equal weights both tails agree. The value $R$ starts and ends at zero and is a multiple of $a$ at meetings. Across a nonbalanced interval an upward crossing of an edge $(R,R+a)$ contributes one precisely if $R<0$. The opposite crossing contributes one precisely if $R\ge0$. There are equally many crossings in the two directions at every edge. Hence the contribution from these intervals is half their total number, as claimed.
\end{proof}

\section{Pieri coefficients at a spectral divisor}

\subsection{Regular moments and projections}

For ordinary monic Macdonald functions~\cite{Mac} use the product basis $P_T=\prod_i P_{\lambda^i}(X_i;q,t)$. The part of \eqref{1.3} preserving the layer degrees is diagonal in this basis with the eigenvalues \eqref{1.4} at $k=1$. All transfers decrease the list of tail sums of layer sizes, weakly in each position and strictly in some position. At independent $q,t,\uu$ the columns $G_T$ are unitriangular with leading product $P_T$. Write $U=\sum_i p_{i,1}$ for the addition operator. Its usual monic rule~\cite{BCS} is
\begin{align}
 UG_T&=\sum_{i,p} A_{i,p}(T) G_{T+(i,p)},\qquad
 A_{i,p}(T)=\psi_{\lambda^i}(p)\prod_{j>i}\Psi_{\lambda^j}(u_i\chi_p/u_j),\notag\\
 \Psi_\lambda(Z)&=\frac{1-r/Z}{1-1/Z}\prod_{p\in\lambda} g(Z/\chi_p),
 \qquad g(z)=\prod_{\xi\in\{q,s,r\}}\frac{1-\xi z}{1-\xi^{-1}z}.
 \label{3.1}
\end{align}
Here $p$ is addable in layer $i$, $\psi$ is the ordinary $p_1$ coefficient, and factors are taken with multiplicity. In terms of the addable and removable sets $\mathsf A(\lambda),\mathsf R(\lambda)$ row cancellation gives
\begin{equation}\label{3.2}
 \Psi_\lambda(Z)=
 \prod_{p\in\mathsf A(\lambda)}\frac{1-r\chi_p/Z}{1-\chi_p/Z}
 \prod_{p\in\mathsf R(\lambda)}\frac{1-r^{-1}\chi_p/Z}{1-\chi_p/Z}.
\end{equation}

The reverse rule for $D=\sum_i r^{i-1}\partial_{i,1}$ has the ordinary derivative coefficient and the product over $j<i$~\cite{BCS}. To check the scalar factor in the moment construction, first use independent parameters. At an addable corner the residue of $\Psi_\lambda(Z)dZ/Z$ equals $1-r$ times the two ordinary coefficients for this addition and its reversal. Indeed, for a box added in row $i$ and column $j$ (both one-based), the ordinary coefficient is the product over earlier rows of
\begin{equation}\label{3.3}
 F(y)=\frac{(1-r y)(1-y/t)}{(1-y)(1-y/q)},\qquad
 y=q^{\lambda_l-j+1}t^{i-l},\qquad l<i,
\end{equation}
and after extracting $1-r$ the remaining factors of the residue give the reverse coefficient by the transposed Pieri formula~\cite{Mac}. More explicitly, if $b_\lambda$ is the inverse squared Macdonald norm, adjunction makes the reverse coefficient equal to $\psi_\lambda(p)(1-t)b_\lambda/((1-q)b_{\lambda+p})$. Cancelling the changed row and column hooks gives exactly the remaining factors. At a removal the residue changes sign since $g(1)=-1$. Both ordinary coefficients are nonzero for $0<q,t<1$ by the hook ratios of the Pieri rule and the ordinary norm. In particular the addable pole is simple and persists when $q\ne t$ in this range. The other addable and removable corners have distinct weights from it, since comparable corners of opposite types can only be neighbours on an axis.

Put $\Phi_T(Z)=\prod_i\Psi_{\lambda^i}(Z/u_i)$. The off-diagonal terms in $[D,(\ad H)^kU]$ cancel since $[D,U]$ is scalar and the weight of the added box is the same in both orders. The residues of $\Phi_T(Z)dZ/Z$ give the diagonal by partial fractions. Expansion at infinity gives, for $k\ge1$,
\begin{align}
 (1-r)[D,(\ad H)^k U]G_T
    &=([Z^{-k}]\Phi_T(Z))G_T,\notag\\
 k[Z^{-k}]\log\Phi_T(Z)&=(1-r^k)\sum_i u_i^k
  +(q^k-1)(s^k-1)(r^k-1)\sum_i\sum_{p\in\lambda^i}(u_i\chi_p)^k .
 \label{3.4}
\end{align}
The logarithm of the matrix series with constant term one and the first line as its remaining coefficients therefore constructs $H_k$ regularly. The three scalar factors in the second line are nonzero for all the parameters under consideration. This proves polynomial dependence on $\uu$ and commutativity by continuation. The first coefficient recovers $H$ by the same generic eigenbasis.

At independent $u_i$ the first $n$ moments recover the ordered tuple by Newton's identities. Each layer is distinguished by its variable and on every line of equal box weights it occupies an initial segment in direction $(a,b)$. At irrational slope each line has at most one lattice site. A separating linear combination of the moments gives the monic columns by projection of $P_T$. They are regular under specialization of $q,t$ at independent $\uu$, so \eqref{3.1} remains valid there.

Let $R=S_\mm$ and let $M_\T$ be the summand over $R$ for the given fibre. Use a linear combination of the moments separating the closed-point fibres, factor its characteristic polynomial according to them, and apply the Chinese remainder theorem. The pairwise resultants are units. This gives polynomial projectors with free images of the prescribed ranks, reducing to the joint generalized eigenspaces. In degree zero take the identity. The construction also works in any localization of $R$ whenever the corresponding lists are separated over the residue field. In each summand the projection of the products $P_T$ indexed by its labels gives a basis. Its minor on those product rows is unitriangular. The generic monic columns have the same property, so their determinant in any regular basis is a unit, even if some entries have poles.

At primes of height one in $R$ the only possible collisions are at $(\Delta_{ij})$ for two layers of the same group. Indeed equal multisets in the residue field must match individual weights. A nonzero difference at the closed point is a unit and the difference of two lifts with equal closed-point weights is a constant times $\Delta_{ij}$ for a cross-layer match. At $(\Delta_{ij})$ all other layers are fixed and lemma~\ref{3} describes exactly the labels with the same residue spectrum. In general they form several cubes together. Separating those cubes by a regular projection has yet to be proved.

\subsection{Corners on a projected walk}

Fix $i<j$ in one group, and work over $\mathcal O=R_{(\Delta_{ij})}$ with $\Delta=\Delta_{ij}$. For layer $j$ let $A_j(d)$ indicate a turn $\V\E$ at projected vertex $d$ and $R_j(d)$ a turn $\E\V$ there. We record these turns before the addition under consideration. For an addition of closed-point weight $\tau_g h^d$ in layer $i$, put $d'=d+b-a$. Then
\begin{equation}\label{3.5}
 \ord_\Delta\Psi_{\lambda^j}(u_i\chi_p/u_j)
   = R_j(d)-A_j(d)+A_j(d')-R_j(d') .
\end{equation}
In fact an addable box of exponent $d$ gives a turn at $d$, and a removable one a turn at $d'$. The numerators in \eqref{3.2} give the other two terms. Every factor involving a layer outside the pair is a unit at this prime.

\begin{lemma}\label{6}
Start with both paths following the inner portion on a balanced interval. Add its entire strip to layer $i$, in any order respecting the boxes. The order along $\Delta$ of the product of the coefficients \eqref{3.1} is $-1$. Adding the strip instead to $j$ gives order zero. Each conclusion is unchanged by choices already made on other balanced intervals.
\end{lemma}
\begin{proof}
The two projected parameters $d,d'$ of a box are strictly inside the interval by \eqref{2.2}. Align the two portions. The lower right vertex of this box cannot lie on the inner path since the box is outside its diagram. By lemma~\ref{4} no translate of that vertex can be there either. Thus only the two terms at $d$ in \eqref{3.5} remain. Their sum over the strip counts the $\E\V$ turns minus the $\V\E$ turns at the upper left vertices on the inner path. These are exactly its interior turns. Indeed an interior turn has the neighbouring square to its lower right inside the strip, as the outer path has no common interior vertex and follows grid edges. The inner path begins with $\V$ and ends with $\E$, so the sum is $-1$. An addition to $j$ has no factor from $i$. Other intervals do not affect the turns used here.
\end{proof}

\section{The local eigenvectors}

For a tuple $T$ let $B(T)$ be the set of balanced intervals on which the later layer $j$ is outer. For $I\subseteq B(T)$ write $T^I$ for the result of reversing these intervals. Every nonempty $I$ strictly decreases the size of the later layer. Freeze all other layers. They are allowed to lie between the two indices.

\begin{lemma}\label{7}
Suppose $B(T)=\emp$ and delete a removable box of exponent $d$ in layer $j$ to obtain $S$. Among additions in the pair of this exponent, $S$ admits only the one restoring $T$. For nonempty $I\subseteq B(S)$, an addition of this exponent to $S^I$ is possible only when $I=B(S)$. If possible, it is in layer $i$, its coefficient has order $|I|$ along $\Delta$, and its result $T'$ satisfies $B(T')=\emp$ and $|\lambda^j(T')|<|\lambda^j(T)|$.
\end{lemma}

\begin{proof}
For irrational slope the hypothesis says that the later partition is contained in the earlier one. Deletion preserves containment, so $B(S)=\emp$. The exponent identifies the missing site uniquely, and it is already present in the earlier layer. This proves the assertion in this case.

Assume \eqref{1.2}. At the vertex $d$ of the later path for $S$ the two consecutive steps are $\V\E$. To restore $T$ they are replaced by $\E\V$, changing the intermediate vertex from $d$ to $d'=d+b-a$. Only the open interval
\begin{equation}\label{4.1}
 (d-a,d+b)
\end{equation}
changes. There the translated horizontal coordinate of the later path strictly increases. If both layers of $S$ could add exponent $d$, these two steps in $T$ would form a balanced interval with the later layer outer, since $d'\ne d$. This proves the first assertion.

Let $x$ be the last meeting strictly before $d$ in $S$ and $y$ the first strictly after it. If either is absent, use the corresponding tail as a boundary. The later path has no vertex in \eqref{4.1} other than $d$, so the change occurs between $x$ and $y$. All intervals of $B(S)$ must be there. The others would persist in $T$. When $d$ is not a meeting there is at most one such interval. When $d$ is a meeting there can be two, one ending and one starting there. Any unequal interval meeting $d$ in this second case has the later path farther right near $d$ after the meeting vertices are aligned. This follows from the incoming $\V$ or the outgoing $\E$ of that path.

For a nonempty reversal to leave a turn $\V\E$ at $d$, both edges of this turn must now be taken by the earlier path. Indeed if $d$ is not a meeting, reversing its interval transfers the whole turn. At a meeting, an edge shared by both paths needs no change, while each unshared edge must be exchanged. Changing just one of two unshared edges gives two straight portions. Thus every unequal portion between $x$ and $y$ must be balanced and reversed, and any shared part is a single edge adjacent to $d$. In particular $x,y$ are actual meetings whenever the addition after reversal is possible. If one side has no meeting, a nonshared edge on that side cannot be exchanged.

Suppose the reversal succeeds. On $[x,y]$ the old difference \eqref{2.1} has the same integral height $k$ at both ends. It stays in $[k,k+1)$ and equals $k$ at any intermediate meeting. In $T$ it is strictly above $k$ in the interior. Indeed any shared edge adjacent to $d$ lies in the changed portion, and the other open portions were already above $k$. If it never reached $k+1$, this would give a member of $B(T)$. It must therefore reach $k+1$ at the only possible new meeting, $d'$. The earlier path there has turn $\V\E$. An incoming $\E$ would imply a meeting at $d-a$ at level $k+1$, and an outgoing $\V$ would imply one at $d+b$ at that level. Both endpoints of \eqref{4.1} were unchanged. The two resulting unequal intervals in $T$ have changes $+1,-1$. In $T'$ their paths are exchanged up to translation, since the same replacement of steps is made after reversing the whole portion. They remain nonbalanced. This proves $B(T')=\emp$.

In $S^I$ the later path follows the original earlier path in the portion in question. Its turn at $d'$ contributes $+1$ to \eqref{3.5}. At $d$ it has an $\E\V$ turn precisely if both adjacent intervals were reversed. In the single-interval case $d$ is absent or the later path is straight there. Thus the total order is respectively two or one, exactly $|I|$. At least one nonempty strip has left the later layer, and the final addition is in the earlier layer. This proves the strict size inequality.
\end{proof}

The proof uses a meeting at a translated vertex even when the two diagrams do not touch in their original coordinates. Without the positive term at $d'$ the pole count in the next induction would fail.

\begin{proposition}\label{8}
Over $\mathcal O$ every label admits a regular vector
\begin{equation}\label{4.2}
 W_T=G_T+\sum_{\emp\ne I\subseteq B(T)}
                  c_{T,I}\,G_{T^I},\qquad
 \ord_\Delta c_{T,I}=-|I|.
\end{equation}
The lists on the separate cubes are bases of direct summands. On a cube the moment action is the regular representation of
\begin{equation}\label{4.3}
 \B=\bigoplus_{J\subseteq\{1,\ldots,e\}}\mathcal O\,
      \Delta^{|J|}\prod_{c\in J}\sigma_c
 \simeq \mathcal O[y_1,\ldots,y_e]/(y_c^2-\Delta y_c)_{c=1}^e,
 \qquad y_c=\Delta\sigma_c .
\end{equation}
\end{proposition}

\begin{proof}
We induct on total degree. Within a degree first consider the labels with $B(T)=\emp$, in increasing order of the size of the later layer. For later size zero the regular projector of section~3 applied to $P_T$ is $G_T$. In this summand all other layers are fixed, and every other label has larger later size. Indeed a single partition is determined by its projected multiplicities. This also handles degree zero.

For positive later size choose a removable box in that layer. Apply $U$ to $W_S$ of the preceding degree from lemma~\ref{7}, then project to the entire target multiset at the prime, including the fixed other layers. By \eqref{3.1} only additions in the pair at the specified exponent can occur. The coefficient of $G_T$ is a unit. Each other contribution, if present, is regular since the order $|I|$ of its addition cancels the order $-|I|$ in \eqref{4.2}. By lemma~\ref{7} its output column is already regular by the inner induction. Subtracting these terms and dividing by the unit proves regularity of $G_T$.

Now take arbitrary $T$. Replace the outer portion of the later layer on every $c\in B(T)$ by the corresponding inner path. This removes its strip, keeping the other layers unchanged. In the resulting label $S$ all these intervals have identical portions and all remaining balanced intervals have the earlier layer outer. Thus $G_S$ is regular by the induction on degree. If $B(T)$ is empty use $W_T=G_T$ as just proved.

Restore the strips in order along the projected walks, in a fixed legal order within each strip. At a desired exponent $d$ use $P_d(\ad H)U$, choosing $P_d$ to equal one at the two weights
\[
 \tau_g h^d(1+z_i),\qquad \tau_g h^d(1+z_j)
\]
and zero at the corresponding weights for all other exponents of the removed strips. Such interpolation over $\mathcal O$ follows by grouping the two weights at each exponent and using unit resultants between groups. Project at the end to the target multiset. All added boxes must then belong to the pair and use the missing exponents. Indeed all other partitions are fixed by the projection and the operations can only add boxes. The missing exponents are distinct by lemma~\ref{4} and the separation of the intervals. Thus the interpolation forces their prescribed order. Each addition changes projected edges only in its own interval by \eqref{2.2}. In each layer a step replacement takes place between the vertices at $d-a$ and $d+b$, so it changes no edge outside the selected interval. On each restored interval the final projected edge multiset allows only its two orientations. Both are possible by the alignment of the endpoints. For a prescribed orientation the indicated additions are unique, since a layer has at most one addable box on a given line.

We have obtained a regular vector supported exactly on the labels $T^I$. Lemma~\ref{6} gives order $-|I|$ on each term, and in particular a unit at $G_T$. Normalization gives \eqref{4.2}. This completes the induction. Since each reversal reduces the later size, the vectors are triangular with diagonal one in the generic monic columns. Hence they form a basis of the whole summand by the determinant observation in section~3. Their disjoint cube supports split it as claimed.

On a cube the diagonal operators $y_c$ are regular linear combinations of the moments and the identity. Indeed subtract the value at $T_0$ in \eqref{2.3} and divide the coefficient matrix by $\Delta$. Modulo $\Delta$ the rows have nonzero factors $k(1+z_j)^{k-1}$. The remaining columns are sums of disjoint sets of columns of the Vandermonde matrix on the distinct nonzero weights in the strips. Taking as many rows as boxes gives full column rank. The operators act diagonally on the generic eigenbasis, and their products satisfy exactly \eqref{4.3}.

For $T_0$ all balanced intervals have the later layer outer. In $W_{T_0}$ the coefficient at a vertex with $r$ earlier outer portions has order $-r$. The vectors $\prod_{c\in J}y_c W_{T_0}$ have determinant a unit in monic coordinates. Indeed the incidence matrix $\one_{\{J\subseteq I\}}$ has determinant one and the powers of $\Delta$ contributed by the columns cancel those from the rows. This gives the regular representation and finishes the proof.
\end{proof}

For $L=2$ one has just the one difference. The argument also works over $R$ itself, since the other denominators used above are units there. Alternatively the projection onto a cube is regular at $(\Delta)$ by proposition~\ref{8} and at every other prime of height one by simple joint spectrum. We will obtain the full statement over $R$ from a common normalization in section~5.

For example, at $t=q^2$ and $U_1=U_2=1$ the fibre of $((3,3),\emp)$ splits into the pairs
\[
 \big\{((3,3),\emp),\,((3,2),(1))\big\},\qquad
 \big\{((1),(3,2)),\,(\emp,(3,3))\big\}.
\]
The sites $(2,1)$ and $(0,0)$ both have weight one. Transferring the corner between them reverses the balanced interval in each pair. The two assignments of signs to the nonbalanced intervals distinguish the pairs. Proposition~\ref{8} gives regular summands despite the equality of all the joint eigenvalues at the closed point. On either pair, subtract the value at $\sigma=0$ from $h_k$. The difference is $\sigma((1+z_1)^k-(1+z_2)^k)$. In the basis $1,y$ of~\eqref{4.3}, reduction therefore gives $H_k-C_k$ as multiplication by $k y$ with $y^2=0$. Each pair gives one chain of length two for $H$, and both chains have the same eigenvalue.

\section{Simultaneous normalization and proof of the block rules}

\subsection{A scalar for each eigenline}

We need to compare the cyclic vectors on different pair divisors. Use the rational functions
\begin{align}
 \zeta(x)&=\frac{(1-qx)(1-sx)}{(1-x)(1-qsx)},\qquad
       \frac{\zeta(x)}{\zeta(1/x)}=g(x),\notag\\
 P^*_\lambda(Z)&=(1-1/Z)\prod_{p\in\lambda}\zeta(\chi_p/Z),\notag\\
 Q^*_\lambda(Z)&=(1-qsZ)\prod_{p\in\lambda}\zeta(Z/\chi_p)
 =\frac{\prod_{p\in\mathsf A(\lambda)}(1-qsZ/\chi_p)}
        {\prod_{p\in\mathsf R(\lambda)}(1-Z/\chi_p)} .
 \label{5.1}
\end{align}
The last equality follows by row cancellation. In particular
\begin{equation}\label{5.2}
 (-qsZ)P^*_\lambda(Z)\Psi_\lambda(Z)=Q^*_\lambda(Z).
\end{equation}
At an addable $p$, $Q^*_\lambda(\chi_p)$ is finite and nonzero. Other addable corners are incomparable with $p$ and the absolute logarithm of their weight ratio is at least $|\log q|+|\log t|>|\log(qs)|$. Removable corners either are incomparable or are direct neighbours. The factor of $p$ itself is $1-qs\ne0$.

Define scalars $c_\lambda$ by $c_\emp=1$ and
\begin{equation}\label{5.3}
 c_{\lambda+p}/c_\lambda=Q^*_\lambda(\chi_p)/\psi_\lambda(p).
\end{equation}
For two boxes addable in either order with weights $x,y$, the ratio of the products of ordinary Pieri coefficients in the orders $x,y$ and $y,x$ is $g(y/x)$. Indeed if the box at $x$ lies higher, its addition changes the factor $F(x/y)$ of \eqref{3.3} to $F(qx/y)$. Division gives $g(y/x)$. The other order follows by inversion. For boxes in different layers the generalized Pieri coefficients have the same exchange ratio by \eqref{3.1} and $g(z)g(1/z)=1$. We will also use this identity in section~9.

The numerators of \eqref{5.3} have exchange ratio $g(y/x)$ by \eqref{5.1}. All orders of single-box additions to a fixed partition are related by adjacent swaps of incomparable boxes. Thus \eqref{5.3} is well defined.

For a box $p$ of layer $i$ in the next formula write $x_p=u_i\chi_p$. Define
\begin{equation}\label{5.4}
 \mathcal D_T=\prod_i c_{\lambda^i}
 \prod_{i<j}\left[
 N_{\lambda^j\lambda^i}(qs\,u_j/u_i)
       \prod_{p\in\lambda^i}(-qs\,x_p/u_j)\right].
\end{equation}
With this choice an addition satisfies
\begin{equation}\label{5.5}
 \frac{\mathcal D_{T+(i,p)}}{\mathcal D_T} A_{i,p}(T)
   =\prod_{l=1}^L Q^*_{\lambda^l}(x_p/u_l).
\end{equation}
Indeed the arm and leg factorization~\cite{FOS,NYS} in the convention \eqref{1.8} is
\begin{align}
 N_{\beta\alpha}(qs\,v)
 &=\prod_{x\in\alpha}(1-v/\chi_x)
   \prod_{y\in\beta}(1-qs\,v\chi_y)
   \prod_{\substack{x\in\alpha\\y\in\beta}}\zeta(v\chi_y/\chi_x).
 \label{5.6}
\end{align}
One can verify it by expanding formal weights. For $F_\lambda=\sum_{p\in\lambda}q^{p_x}s^{p_y}$ and the bar inverting $q,s$, the sum of monomials multiplying $v$ in the linear factors on the left is
\[
 qs F_\beta+\overline F_\alpha-
                      (1-q)(1-s)F_\beta\overline F_\alpha .
\]
For $\beta=\emp$ reverse the columns in each row of $\alpha$. When adding a box $(i,j)$ to $\beta$ in one-based indices, divide the increment of the arm sum by $q^j s^i$. It is
\[
 (q-1)\sum_{k=1}^{j-1}q^{-k}s^{-\alpha'_k}
       +q^{1-j}s^{-\alpha'_j}
       +(s-1)\sum_{l=1}^{\alpha'_j}q^{-\alpha_l}s^{-l}.
\]
Summing over $\alpha$ by columns up to $j-1$ and by rows thereafter gives $1-(1-q)(1-s)\overline F_\alpha/(qs)$, as required. Sending each formal weight $w$ to $1-vw$ multiplicatively gives \eqref{5.6}. In a pair $i<j$ the ratio in \eqref{5.6} for an addition to $j$ is $Q^*_{\lambda^i}(x_p/u_i)$ with $x_p$ now from layer $j$. For an addition to $i$ it is $P^*_{\lambda^j}(x_p/u_j)$. The extra monomial in \eqref{5.4} and \eqref{5.2} turn this into $Q^*$ after the Pieri coefficient is included. Equation~\eqref{5.3} handles the adding layer.

\subsection{The regular lattice on every pair}

For a generic vector $v=\sum_T v_T G_T$ define its coordinates
\begin{equation}\label{5.7}
 f(T)=\mathcal D_T v_T .
\end{equation}
We prove that the image of $M_\T$ is $\J_\mm$. On a cube at $\Delta$ take the cyclic vector constructed in proposition~\ref{8} by restoring all balanced intervals from their inner paths. Call the starting tuple $S_0$. For the moment omit the final normalization of the coefficient at $G_{T_0}$. By \eqref{5.5} the values \eqref{5.7} on that cube are $\mathcal D_{S_0}$ times the products of the right sides of \eqref{5.5} along the restoring paths.

These products form a unit of the algebra $\B$ in \eqref{4.3}. We give the details, since equality of their residues on edges alone would not imply all the face divisibilities. First perform the additions on a single interval $c$, starting at $S_0$. At each step all factors on the right of \eqref{5.5} are units. Every layer outside the chosen pair has independent weight at the prime. For the adding layer use \eqref{5.1} at an addable box. For the other member of the pair the boundary remains the inner path. Its $Q^*$ can have a zero or pole only from a turn at the lower right projection $d'$ of the box. Lemma~\ref{4} excludes this vertex on the inner path. The products for the two orientations agree modulo $\Delta$. At each step the new weight is the same at $\Delta=0$, and the combined multiset of the boxes already in the pair is identical. Therefore the rational functions of an auxiliary argument $Z$ given by $\prod_l Q^*_{\lambda^l}(Z/u_l)$ agree there, by \eqref{5.1}. The corner formula justifies evaluation at the added weight. This gives a unit depending on one sign, in $\B$.

When successive intervals are restored, the additional factors relative to these single-interval products are exactly
\begin{equation}\label{5.8}
 \zeta(x_p/x_q)
\end{equation}
for a new box $p$ and a previously restored box $q$ of another interval. Their exponents differ by at least $a+b$ by \eqref{2.2}. Therefore every numerator and denominator in \eqref{5.8} is a unit at the prime. Each $x_p$ is in $\B$, since its two choices differ by a constant times $\Delta$ and depend on one sign. Any element of $\B$ whose vertex values are units is invertible in $\B$. Its multiplication determinant is the product of these values, as seen over the fraction field. This proves the assertion for \eqref{5.8}, hence for the whole product.

At the zero vertex the unnormalized coefficient of $G_{T_0}$ is a unit. Thus $\mathcal D_{S_0}$ has the same order as $\mathcal D_{T_0}$, namely $m$. Proposition~\ref{8} now gives the exact image $\Delta^m\B$ on this cube. At all remaining height-one primes outside the pair divisors the monic columns are regular bases and the factors \eqref{5.4} are units. Both $M_\T$ under \eqref{5.7} and $\J_\mm$ are determined by these localizations. For $M_\T$ use a free basis and unique factorization in $R$. For $\J_\mm$ apply the same condition to the multilinear coefficients divided by the prescribed powers in \eqref{1.10}. This proves the asserted image. The moments act by \eqref{1.11} over the fraction field and hence on this lattice.

\subsection{Degrees, poles and block lengths}

Order the labels by any linear extension of the tail-sum order, smaller first. In $\J_\mm$ consider functions supported on the first $k$ labels and let $T$ be the last of them. The values at $T$ form exactly the ideal $\mathcal D_T R$. Indeed the monic coordinate there equals the coefficient of the leading product $P_T$ for a vector supported on this initial set. It belongs to $R$, and the projection of $P_T$ to the fibre gives value one in the monic coordinate. By \eqref{1.8}--\eqref{1.9} and \eqref{5.4}, a homogeneous generator of the ideal is
\begin{equation}\label{5.9}
 \prod_{i<j}(z_i-z_j)^{D_{ij}(T)} .
\end{equation}
The same statement holds over $S$. Both value ideals before localization are homogeneous, and localization at $\mm$ detects equality of homogeneous ideals. For example one may clear a denominator with nonzero constant term and take the homogeneous component of the required degree. Lifting \eqref{5.9} successively gives a homogeneous triangular free basis. Reduction proves the module and degree assertions of theorem~\ref{2}.

At the pair prime the coordinate of $G_T$ is $\mathcal D_T$ times a single vertex indicator. The top multilinear coefficient of that indicator is $\pm1$. Its pole order in the lattice $\Delta^m\B$ is $m+e-D_{ij}(T)$, the number of later outer intervals by \eqref{2.4}. The dual monic row has pole order $D_{ij}(T)-m$ since the values at its vertex in that lattice generate $\Delta^m\mathcal O$. All other possible prime poles were excluded by the multiset test. This completes theorem~\ref{2}. It also gives the reduced spectral denominator of each monic column by multiplying the indicated binomials with their pole orders. Only finitely many exponents can arise in fixed degree.

For two layers the scalar $\Delta^m$ can be removed from each cube module by an isomorphism. The ordinary reduction of \eqref{4.3} has $y_c^2=0$. The moments generate this algebra by \eqref{2.3} and the Vandermonde argument. The first moment acts up to its constant by
\begin{equation}\label{5.10}
 \sum_c y_c\sum_{d\in E_c}\tau_g h^d .
\end{equation}
Every coefficient is nonzero since $h>0$ and $\tau_g\ne0$. Rescale the generators. The sum of the generators on this ring has the Lefschetz strings of $(\PP^1)^e$~\cite{Voi}, giving the multiplicities in \eqref{1.7}. Here the degree-$j$ part has dimension $\binom ej$ and each primitive vector gives a string of length $e+1-2j$. The common kernel of the generators is the top line, and lemma~\ref{3} supplies the number of copies. This proves theorem~\ref{1}.

\section{Isolated plane partitions}

Set $U_i=1$ for all $i$. Write $\T_\pi$ for the tuples of height array $\pi$, so that $C_k=\sum_p\pi_p\chi_p^k$. In this section we first state the block formula and its geometric form. We then prove the comparison between the module of theorem~\ref{2} and the algebra needed for the geometry.

For $i<j$ take the edge-connected components of the symmetric difference $\lambda^i\triangle\lambda^j$. Each lies entirely in one of the layers. At \eqref{1.2} retain a component if it contains no rectangle with $a$ columns and $b$ rows. At irrational slope retain every component. Count the retained components in layer $j$, summed over $i<j$, and denote the result by $d(T)$. Form
\begin{equation}\label{6.1}
 B_\pi(z)=\sum_{T\in\T_\pi}z^{d(T)}=\sum_{k=0}^{\delta}b_kz^k,
 \qquad \delta=\deg B_\pi,\qquad b_{-1}=0 .
\end{equation}

\begin{theorem}\label{9}
For isolated $\pi$ the joint generalized eigenspace has dimension $|\T_\pi|$. The number of retained components summed over all layer pairs, counting both orientations, is $\delta$ at every tuple. At eigenvalue $C_1$ the blocks on this space are
\begin{equation}\label{6.2}
 b_k-b_{k-1}\ \text{blocks of length}\ \delta+1-2k,
 \qquad 0\le k\le\lfloor\delta/2\rfloor .
\end{equation}
In particular $H$ is scalar there precisely when no component is retained.
\end{theorem}

To describe the corresponding moment action, we use a variety of subspaces. Let $W=\C^L$ and fix a diagonal endomorphism $A$ of $W$ with distinct diagonal entries. Put $\ee_1=(1,0)$ and $\ee_2=(0,1)$. Define $\Y_\pi$ by
\begin{align}
 &K_p\subseteq W,\quad \dim K_p=L-\pi_p,\quad
 K_p\subseteq K_{p+\ee_1},K_{p+\ee_2},\notag\\
 &A K_p\subseteq K_{p+w},\qquad w=(a-1,b-1).
 \label{6.3}
\end{align}
Omit the second line at irrational slope. Here and below $p$ runs over $\Z_{\ge0}^2$. Only the finite support requires choices. Write $\QQ_p=W/K_p$ for the tautological quotients.

The first line of~\eqref{6.3} describes the fixed component studied by Buryak~\cite{Bur}. His commuting grid of surjections gives the subspaces $K_p$ by taking kernels of the composites from $W$. Conversely the quotients $W/K_p$ and the natural maps between them recover that grid. Both operations commute with base change. At rational slope the second line imposes an additional condition on this component. We will identify the moment action on its zero locus.

\begin{theorem}\label{10}
For isolated $\pi$, $\Y_\pi$ is smooth projective of pure dimension $\delta$ with Poincar\'e polynomial \eqref{6.1} in half-degrees. There is a linear identification of the joint generalized eigenspace with $H^*(\Y_\pi,\C)$ under which $H_k$ acts by multiplication by
\begin{equation}\label{6.4}
 h_k=\sum_p\chi_p^k\sum_{\alpha\text{ a Chern root of }\QQ_p}(1+\alpha)^k.
\end{equation}
In particular $H-C_1$ acts by a K\"ahler class in positive dimension.
\end{theorem}

\subsection{A criterion for a pair of layers}

In the rational case put $v=(a,b)$ and $w=v-(1,1)$. Fix two layers. Let $\lambda$ and $\mu$ be their union and intersection and put $E=\lambda\setminus\mu$. Thus $E$ records the sites of height one for this pair. The set
\begin{equation}\label{6.5}
 K(E)=\{p\in E:p+w\in E\}
\end{equation}
consists of the upper left corners of the $a$ by $b$ rectangles in $E$. This follows from order convexity.

\begin{lemma}\label{11}
For two layers the array is isolated if and only if
\begin{equation}\label{6.6}
 E\cap(E-v)=\emp,\qquad K(E)\text{ is empty or edge-connected}.
\end{equation}
For isolated $\pi$ both conditions hold for every pair in every $T\in\T_\pi$.
\end{lemma}
\begin{proof}
If $F=E\cap(E-v)$ is nonempty, replace $\mu$ by $\mu\cup F$ and $\lambda$ by $\lambda\setminus(F+v)$. Both are ideals, since $F$ is lower and $F+v$ upper inside $E$. The changes preserve all line sums and alter the array since $F$ is finite and nonempty.

Assume henceforth $F=\emp$. Use the nested boundaries of $\lambda$ and $\mu$ in the unshifted quadrant, where $y$ increases downwards. By lemma~\ref{3} their joint line sums determine and are determined by the projected edges.

Write $l_y,m_y$ for the row lengths of $\lambda,\mu$ starting at $y=0$, and $l_{-1}=m_{-1}=+\infty$. At height $y$ the inner boundary has vertices in $[m_y,m_{y-1}]$, and similarly for the outer one. At a projected meeting the outer vertex differs from the inner one by $kv$ with $k\ge0$. A negative $k$ contradicts nesting, since at a fixed projection the outer path is weakly farther to the right. If $k\ge2$, the inner vertex $p$ and $p+v$ are both in $E$, contrary to $F=\emp$. Meetings with $k=1$ correspond exactly to $p\in K(E)$. Indeed $F=\emp$ gives $l_{y+b}-a\le m_y$, so
\[
 m_y\le x\le l_{y+b-1}-a
 \quad\Longrightarrow\quad x\le m_{y-1},\quad x+a\ge l_{y+b}.
\]
These are precisely the two boundary conditions together with the displayed bounds.

Another decomposition of the projected steps into two paths amounts to exchanging continuations at common projected vertices. The steps strictly increase the projected coordinate, so one can make these choices successively. A switch at a meeting with $k=0$ has no effect on the lift of the combined edges. Between adjacent vertices of $K(E)$ both paths use the same projected edge, since the two corresponding lifted vertices are neighbours on each boundary. If $K(E)$ is connected, all meetings with $k=1$ therefore form one common segment, possibly a point. A net exchange there would shift the terminal tails by opposite nonzero multiples of $v$, incompatible with ending at $y=0$. In fact the difference of the two horizontal coordinates changes by $a$ in going from coincidence to the translated segment and by $-a$ on returning, up to simultaneous reversal. The terminal difference has to vanish. Without a net exchange the combined multiset of lifted edges is unchanged. Their horizontal steps at each height determine the summed array, for instance by the same box addition computation with two formal variables.

If $K(E)$ is disconnected, take successive meetings with $k=1$ in different components. Swap the intervening portions, translating them by $v$ and $-v$ so their endpoints fit. The resulting paths are monotone and stay in the quadrant by their endpoints. The two projected portions have different step sequences, since identical sequences would connect the meetings inside $K(E)$. The lifted union changes. Indeed the change equals a nonzero finite difference of edge lists minus its translate by $v$, which cannot vanish. This gives a different array. Finally any change for two layers would also change the full array with all other layers held fixed.
\end{proof}

\begin{corollary}\label{12}
If the skew set $\Omega=\{p:0<\pi_p<L\}$ contains no $a$ by $b$ rectangle, then $\pi$ is isolated. Its statistic \eqref{6.1} retains every component.
\end{corollary}
\begin{proof}
Along each line in direction $v$ the heights are $L$ up to at most one intermediate height, then zero. Otherwise two sites in $\Omega$ on that line force a rectangle. Suppose another array with the same sums differs on a line of maximal $ay-bx$ among changed lines. On that line some $p$ loses height and some site at or beyond $p+v$ gains height by the packed form of the original heights. The new height at $p+v$ is positive. The sites $p+\ee_2$ and $p+v-\ee_1$ are on unchanged lines since the values of $ay-bx$ increase by $a$ and $b$, respectively. The first has height less than $L$ and the second has positive height, by monotonicity in the new array. The rectangle between them lies in $\Omega$, a contradiction. All pair differences are contained in $\Omega$.
\end{proof}

\subsection{Removing the common factors on all cubes}

Suppose $\pi$ is isolated. Fix $i<j$ and all other layers. The heights of this pair determine its union $\lambda$, intersection $\mu$ and difference $E=\lambda\setminus\mu$. Each component of $E$ belongs entirely to one of the layers and can be assigned independently. Indeed along any edge the two sites of height one have to belong to the same layer, and any two comparable sites in $E$ are joined by a monotone path in $E$. Let $\cC$ be the set of components and $\cC_0$ the retained ones. Index this cube by subsets $B\subseteq\cC$, placing the components of $B$ in layer $i$ and the rest in $j$. Write $\sigma_c(B)=\one_{\{c\in B\}}$, $\sigma_J=\prod_{c\in J}\sigma_c$ and $\Delta=u_i-u_j=z_i-z_j$.

Define $\A\subseteq S^{\T_\pi}$ by requiring on each such cube
\begin{equation}\label{6.7}
 f|_{\rm cube}\in\bigoplus_{J\subseteq\cC} S\,\Delta^{|J\cap\cC_0|}\sigma_J .
\end{equation}
In particular there is no congruence along an omitted component. This is an algebra, since $\sigma_c^2=\sigma_c$. We keep $h_k(T)$ as in \eqref{1.11}.

For partitions $\alpha,\beta$ let $M(\alpha,\beta)$ be the number of edge components of
\[
 \{p\in\Z_{\ge0}^2:p+w\in\alpha,\ p\notin\beta\}.
\]
At irrational slope set $M(\alpha,\beta)=0$. Introduce the signed polynomial
\begin{equation}\label{6.8}
 P(T)=\prod_{i\ne j}(z_i-z_j)^{M(\lambda^i,\lambda^j)}.
\end{equation}
The order in each difference will matter when a third layer lies between the two under consideration.

\begin{proposition}\label{13}
Multiplication by $P$ identifies $\A$ with $\J$ on $\T_\pi$. Its degree shift is independent of $T$. In particular the map
\begin{equation}\label{6.9}
 f\longmapsto\sum_{T\in\T_\pi}\frac{P(T)}{\mathcal D_T}\,f(T)G_T
\end{equation}
identifies $\A_\mm$ with $M_{\T_\pi}$ and intertwines multiplication by $h_k(T)$ with $H_k$.
\end{proposition}

\begin{proof}
The portions between successive ordinary meetings of the two nested boundaries, after deleting common edges, are precisely the components of $E$. Indeed their strips are connected by the row overlap argument following lemma~\ref{3}, and different strips can touch only at vertices. At rational slope lemma~\ref{11} allows at most one component containing a rectangle. On every retained component there is no additional projected meeting, so the strip is one balanced interval. In the omitted component the meetings with displacement $v$ form one common segment, possibly a single vertex. The two unequal portions on its sides have opposite changes of magnitude one in \eqref{2.1}. Thus fixing the orientation of the omitted component, if present, gives exactly a cube of \eqref{1.10}. By lemma~\ref{5} its shift $m$ equals the number of omitted components. At irrational slope there are only the ordinary meetings, with $m=0$.

For this pair the set counted by $M(\lambda^i,\lambda^j)$ consists of the placements of the rectangle in $\lambda^i\setminus\lambda^j$. Its number of components is one if the omitted component is in layer $i$, and zero otherwise. Consequently the two factors of \eqref{6.8} belonging to the pair give $\pm\Delta^m$, with sign constant on each balanced cube. On that cube the localization of \eqref{6.7} is just $\B$ of \eqref{4.3}, since the functions of any omitted sign split into two independent copies.

We check that all the remaining factors together form a unit of $\B$. For rational slope let $f_\beta$ be the indicator of the complement of $\beta$ in the quadrant, extended by zero outside the quadrant. Write
\begin{align}
 \partial_{12} f_\beta(p)
 &=f_\beta(p)-f_\beta(p-\ee_1)-f_\beta(p-\ee_2)+f_\beta(p-\ee_1-\ee_2),\notag\\
 M(\alpha,\beta)&=\sum_{p\ge0}\one_\alpha(p+w)\,\partial_{12}f_\beta(p).
 \label{6.10}
\end{align}
For the second identity sum over the partition $\{p\ge0:p+w\in\alpha\}$. In row $y$ the first horizontal difference counts the start of the portion outside $\beta$ if it exists. The subtracted difference from row $y-1$ counts overlap with the preceding row, since the two row lengths of each partition are weakly decreasing. Each nonempty row is an interval. Counting such rows and subtracting their overlaps gives the component count.

In \eqref{6.10} the dependence on either indicator separately is affine. As the signs vary, $\one_{\lambda^i}$ and $\one_{\lambda^j}$ are affine in them with constant sum. For a third layer $k$, the exponents $M(\lambda^i,\lambda^k)$ and $M(\lambda^j,\lambda^k)$ therefore have constant sum, and the same holds with both arguments reversed. Factoring out the values at the zero vertex leaves a product of factors
\[
 \left(\frac{z_i-z_k}{z_j-z_k}\right)^{n_c\sigma_c},\qquad n_c\in\Z .
\]
The reversed differences have the same ratio. Each factor is a unit of $\B$ because it depends on a single sign and its two values are congruent units modulo $\Delta$. This proves all face conditions, including those on faces of dimension greater than one.

It follows that $P\A$ and $\J$ agree at each prime $(\Delta_{ij})$. Away from these primes in codimension one both give all tuples. The intersection argument of section~5 applies to $\A$ as well, and multiplication by $P$ is invertible over the fraction field. This proves equality over $S$. Since $M(\lambda^i,\lambda^i)=0$, summing \eqref{6.10} over all ordered pairs gives the common degree
\begin{equation}\label{6.11}
 \gamma_\pi=\sum_{p\ge0}\pi_{p+w}\,\partial_{12}
    \big(L\one_{\Z_{\ge0}^2}-\pi\big)(p),
\end{equation}
where $\pi$ is extended by zero. Take $\gamma_\pi=0$ at irrational slope. Finally \eqref{5.7} gives \eqref{6.9} and the moment action.
\end{proof}

There are two orientations in the degree counts. The factor in \eqref{2.4} counts a retained strip in the earlier layer, whereas \eqref{6.1} counts it in the later one. For the reversed tuple $T^{\rm rev}$ this gives
\begin{equation}\label{6.12}
 D(T)=\gamma_\pi+d(T^{\rm rev}).
\end{equation}
In particular the two counts give the same distribution after the common shift.

\subsection{An explicit basis from ordered additions}

The comparison also gives a basis in the original monic coordinates which treats all the components of $E$ at once. Fix the pair as above and work over $\mathcal O=R_{(\Delta)}$. For each component $c$ put
\begin{equation}\label{6.13}
 F_c=\prod_{p\in c}\Psi_\mu(\chi_p u_i/u_j),\qquad
 e_c=\one_{\{c\in\cC_0\}} .
\end{equation}

\begin{lemma}\label{14}
One has $\ord_\Delta F_c=-e_c$.
\end{lemma}
\begin{proof}
At a lattice site $p$, before identifying equal weights, the excess of poles over zeros in \eqref{3.2} is
\[
 d(p)-d(p+\eta),\qquad d(p)=\partial_{12}f_\mu(p),\qquad \eta=(1,1).
\]
Indeed $d$ is the indicator of addable corners minus the indicator of removable corners shifted by $\eta$. For $p\in c$ one has $d(p+\eta)=0$. The sum of $d$ on $c$ is one, by the row count in \eqref{6.10} applied to $\nu=\mu\cup c$ with zero shift. This proves the formula at irrational slope.

At rational slope sum also over $p+kv$ for nonzero integers $k$. For $k>0$ both terms vanish, since every site used in the differences lies weakly beyond $p$. For $k=-l<0$ the two sums count the components of
\[
 \{p\in c:p-lv\in c\},\qquad
 \{p\in c:p-lv+\eta\in c\},
\]
respectively. In fact for $z\ge0$ the sum of $d(p-z)$ over $p\in c$ can be extended to $p\in\nu$, since $d(p-z)$ vanishes on $\mu$. The row count applied to $\{p\ge0:p+z\in\nu\}$ gives this assertion. The first set is empty by \eqref{6.6}. For $l\ge2$ the second is empty as well, by order convexity and $lv-\eta\ge v$. For $l=1$ the second is a translate of $K(c)$, which is connected when nonempty by lemma~\ref{11}. The net excess of poles is therefore $e_c$.
\end{proof}

Order the components from top to bottom, and within each use increasing row then column. At a fixed choice of the other layers begin with $\mu$ in both layers. For a given $B\subseteq\cC$, add all the boxes of $E$ in the indicated order to the layer prescribed by $B$. Write $a_B$ for the product of the coefficients \eqref{3.1} along this path. All are nonzero in the fraction field. Denote the resulting monic column by $G_B$.

\begin{lemma}\label{15}
On the cube a basis of the regular summand over $\mathcal O$ is
\begin{equation}\label{6.14}
 \left(\prod_{c\in J} F_c^{-1}\right)
             \sum_{B\supseteq J}a_B G_B,\qquad J\subseteq\cC .
\end{equation}
\end{lemma}
\begin{proof}
Begin with the monic column of $(\mu,\mu)$ in these two colours, leaving the other layers unchanged. It is regular by proposition~\ref{8}, since there is no balanced interval. For the prescribed order use the interpolation operators of section~4 and project to the full pair multiset. All box exponents in $E$ are distinct by \eqref{6.6} and order convexity, or by injectivity at irrational slope. Any contributing path must end in one of the indicated orientations, since $\pi$ is isolated. The prescribed order gives one path for each orientation. Thus $W_0=\sum_B a_B G_B$ is regular.

The order of $a_B$ equals $-|B\cap\cC_0|$. For a component assigned to the later layer all coefficients are units. For one assigned to the earlier layer the only possibly nonunit factor is $F_c$, up to factors $g(\chi_p u_i/(\chi_q u_j))$ from earlier additions in different components. These are units. Such sites are incomparable, so the absolute logarithm of their weight ratio at equal weights is at least $|\log q|+|\log t|$, greater than each of $|\log q|,|\log s|,|\log r|$. Apply lemma~\ref{14}.

Under the inverse of \eqref{6.9} the value of $W_0$ at $B$ is $\mathcal D_T a_B/P(T)$, a unit at every vertex since the orders of the three factors are $m+|B\cap\cC_0|$, $-|B\cap\cC_0|$ and $m$, respectively. This gives a unit of the algebra \eqref{6.7} over $\mathcal O$, by the multiplication determinant. Multiplying its basis in \eqref{6.7} by this unit and replacing $\Delta^{|J\cap\cC_0|}$ by the associated scalar $\prod_{c\in J}F_c^{-1}$ gives exactly \eqref{6.14}.
\end{proof}

\section{Subspaces and the block formula}

Let $Y$ denote the variety given by the first line of \eqref{6.3}. This variety is smooth, connected and projective. Indeed choose the flag of $K_{xx}$ first. In increasing order of the distance from the main diagonal, choose independently the subspaces
\begin{equation}\label{7.1}
 \begin{aligned}
 K_{x-1,y}\subseteq K_{xy}\subseteq K_{x,y+1}&\quad(x>y),\\
 K_{x,y-1}\subseteq K_{xy}\subseteq K_{x+1,y}&\quad(y>x).
 \end{aligned}
\end{equation}
The two bounding spaces are nested by the preceding choices. This exhibits a tower of relative Grassmannians. For example when $x>y+1$ the subspace $K_{x-1,y+1}$ witnesses nesting of the two bounds. When $x=y+1$ the bounds themselves are consecutive terms of the diagonal flag. The diagonal torus $\TT=(\C^\times)^L$ acts on $W$ and fixes the coordinate subspaces. At a fixed point $T$, the colour $i$ belongs to the quotient $\QQ_p$ precisely for $p\in\lambda^i$. We use $z_i$ for the equivariant first Chern class of the $i$-th coordinate line, identifying $S=H^*_\TT(\mathrm{pt},\C)$ in half-degrees.

\subsection{The extra equations}

For $d\in\Z_{\ge0}^2$ consider families of maps
\begin{equation}\label{7.2}
 f_p:K_p\longrightarrow \QQ_{p+d}
\end{equation}
compatible with the inclusions at adjacent sites and the corresponding quotient maps. Write $\mathcal E_d$ for the kernel of these compatibility equations over $Y$. In particular $\mathcal E_0=TY$ by differentiating the inclusions.

\begin{lemma}\label{16}
The kernels $\mathcal E_d$ are vector bundles on $Y$. At a fixed point $T$ the multiplicity of weight $z_j-z_i$ for $i\ne j$ is the number of components of
\begin{equation}\label{7.3}
 D_{ij}(d)=\{p\ge0:p\notin\lambda^i,\ p+d\in\lambda^j\}.
\end{equation}
There are no zero weights.
\end{lemma}
\begin{proof}
Take the complex with terms
\[
 \bigoplus_p\Hom(K_p,\QQ_{p+d})\longrightarrow
 \bigoplus_{p,l}\Hom(K_p,\QQ_{p+d+\ee_l})
 \longrightarrow\bigoplus_p\Hom(K_p,\QQ_{p+d+(1,1)}).
\]
In the middle term $p$ runs over the quadrant and $l$ over the two directions. All sums have finite support. The first differential is the difference along each edge, composing at the source by inclusion or at the target by projection. The second takes the oriented sum along the boundary of each square with the same conventions. Commutativity gives a complex.

At a coordinate point the part from $i$ to $j$ is the cellular cochain complex of the grid on \eqref{7.3}, with all edges and squares whose vertices lie in that set. Indeed a cell contributes exactly when its smallest vertex is outside $\lambda^i$ and its largest vertex translated by $d$ is in $\lambda^j$. For $i=j$ the set is empty. Each component is contractible. Its rows are intervals of vertices, and successive rows within a component are joined over their nonempty interval of overlap. Adjoining the strip and then the next row along this interval preserves contractibility. Thus the complex is exact in positive degrees at all fixed points. Failure of exactness is a closed torus-invariant locus. If nonempty it would contain a coordinate point by projectivity, taking a limit along a one-parameter subgroup with distinct weights. This proves constant ranks and the stated description of the kernel.
\end{proof}

The second line of \eqref{6.3} is the zero locus of the section of $\mathcal E_w$ obtained by restricting $A$ and then projecting. At a fixed point $D_{ij}(w)$ is exactly the set of placements of a rectangle inside $\lambda^j\setminus\lambda^i$. It is empty or connected by lemma~\ref{11}. The derivative along a change of subspaces by $1+\epsilon B$, in a moving frame, is the restriction of $[A,B]$ followed by projection. On taking $B$ to be the matrix unit from $i$ to $j$ this is the constant section on $D_{ij}(w)$ multiplied by the difference of the two diagonal entries. These derivatives span the fibre by lemma~\ref{16}. The section is transverse everywhere on its zero locus, since the locus of failure is again closed and torus-invariant. This proves smoothness and pure dimension. At irrational slope we use $Y$ itself.

Subtracting the character of $\mathcal E_w$ from that of $TY$ at rational slope, or simply using $TY$ at irrational slope, gives one copy of $z_j-z_i$ per retained component in $\lambda^j\setminus\lambda^i$. A one-parameter subgroup with strictly increasing exponents on the coordinate lines has attracting dimension $d(T)$. The Bia{\l}ynicki-Birula decomposition~\cite{BBi} gives \eqref{6.1} as the Poincar\'e polynomial in half-degrees. The odd cohomology vanishes and the top half-degree is the dimension. This also proves the assertion about the total number of retained components.

\subsection{Restriction to two colours}

Equivariant cohomology of $\Y_\pi$ is free over $S$ since the ordinary cohomology is even. Restriction to the fixed points is injective by localization~\cite{AFul}. We claim that its image is precisely $\A$. Both sides are determined by their localizations at height one, by the intersection argument in section~5. We recall the local argument to include the case of repeated tangent characters.

Inverting all pair differences gives the full fixed point ring. At the prime $(z_i-z_j)$ one can first restrict to the fixed locus of the subtorus on which the $i$-th and $j$-th characters agree. Indeed all other tangent weights at the coordinate points are units there. Equivalently, the torus stabilizer of a subspace configuration is given by equalities of coordinate characters, as follows by grouping coordinates into the joint character spaces of its stabilizer. The full block scalar torus on those spaces fixes the same configuration. Thus the localization theorem removes precisely the strata required for this restriction.

Fixing the other colours in the subtorus locus, we have one line in $\C e_i+\C e_j$ at each site of $E$. Inclusions force a single line per component. For an omitted component the condition $A K_p\subseteq K_{p+w}$ requires that line to be $A$-invariant, leaving two coordinate choices. Conversely these are all the conditions, since comparable sites in $E$ belong to the same component. The subtorus locus for the cube is therefore
\begin{equation}\label{7.4}
 \prod_{c\in\cC_0}\PP^1\times
 \prod_{c\in\cC\setminus\cC_0}\{0,1\}.
\end{equation}
The equivariant projective bundle formula gives the restriction basis $1,\Delta\sigma_c$ for each projective line, after subtracting one endpoint character and choosing the sign. The two points contribute $1,\sigma_c$. Their products give exactly \eqref{6.7}. This proves the claim.

At each fixed point the Chern roots of $\QQ_p$ are the $z_i$ of the layers containing $p$. Hence the equivariant lift of \eqref{6.4} restricts to $h_k(T)$. By proposition~\ref{13} and reduction modulo $\mm$ this proves theorem~\ref{10}, including the action of all moments. For $k=1$ we have
\begin{equation}\label{7.5}
 h_1-C_1=\sum_p\chi_p\,c_1(\QQ_p).
\end{equation}
All coefficients are positive. The class is the restriction of a positive sum of the Pl\"ucker classes in the product of the nonconstant Grassmannians. It is K\"ahler on every positive-dimensional component. Hard Lefschetz~\cite{Voi} now gives $b_k-b_{k-1}$ primitive vectors in degree $2k$ with chain length $\delta+1-2k$, also valid for $\delta=0$. This completes theorem~\ref{9}.

The product in the unconstrained case below is Buryak's fixed-component formula~\cite{Bur}. The flag construction~\eqref{7.1} computes it by choosing successive diagonals. The rectangle test determines when the extra equations leave this calculation unchanged.

\begin{corollary}\label{17}
For irrational slope, or when $\Omega$ contains no $a$ by $b$ rectangle, the polynomial $B_\pi$ is the product of the Grassmannian polynomials from \eqref{7.1} and the diagonal flag. For $L=2$ and isolated $\pi$, if the difference has $c$ components and $e$ of them are retained, the polynomial is $2^{c-e}(1+z)^e$.
\end{corollary}
\begin{proof}
In the first case the extra equations are vacuous. If both $K_p\ne0$ and $K_{p+w}\ne W$, monotonicity would put the rectangle in $\Omega$. Each Grassmannian of $l$-planes in dimension $m$ contributes $\prod_{k=1}^l(1-z^{m-l+k})/(1-z^k)$ by the projective flag construction and Leray--Hirsch~\cite{AFul}. The two-layer case is \eqref{7.4}.
\end{proof}

In particular, for $n<ab$ the unmodified formula always holds. In degree $ab$ the only possible change comes from the single rectangle $(a^b)$ in one layer, with $L\ge2$. The $L$ labels give a single length-$L$ chain at irrational slope, but $L$ independent eigenvectors at \eqref{1.2}. The array is isolated in this degree, as any box with both coordinates at least $a,b$ respectively would require at least $(a+1)(b+1)$ boxes in one layer. For $q=t$ all transfers in \eqref{1.3} vanish, so the product Schur basis diagonalizes $H$ directly.

\section{Single rows and chromatic symmetric functions}

In the polynomial model \eqref{6.7} the symmetric group $\mathfrak S_L$ acts by relabelling the layers and the variables together,
\begin{equation}\label{8.1}
 (\tau f)(T)=\tau\big(f(\tau^{-1}T)\big),\qquad \tau(z_i)=z_{\tau(i)} .
\end{equation}
Changing the orientation of a cube coordinate replaces $\sigma_c$ by $1-\sigma_c$, preserving \eqref{6.7}. Thus the action descends modulo $\mm$ and commutes with all \eqref{6.4}. Through \eqref{6.9} it gives an action on the generalized eigenspace. The order of the factors in \eqref{1.3} matters, so \eqref{8.1} is a transported action. The bare permutation of the alphabets need not commute with $H$.

For any isolated array put $N=H-C_1$ and let $V_{2k}$ be degree $2k$ in the cohomology model. The primitive space
\begin{equation}\label{8.2}
 P_k=\ker(N^{\delta-2k+1}:V_{2k}\to V_{2(\delta-k+1)}),
 \qquad 0\le k\le\delta/2
\end{equation}
is a representation indexing the chains of length $\delta+1-2k$. By Lefschetz decomposition its Frobenius characteristic is $\ch V_{2k}-\ch V_{2k-2}$, with negative degrees set to zero.

Suppose now that all the layers are single rows, allowing the empty row. List the lengths in increasing order with repetitions,
\[
 0\le l_1\le\cdots\le l_L,\qquad m_d=\#\{j:l_j=d\}.
\]
The array is isolated. A second row would supply the weight $s>1$, while all row weights are at most one. The multiplicities at $1,q,q^2,\ldots$ recover all the lengths.

Set $c=a$ when $t=q^a$ for an integer $a\ge2$, and $c=+\infty$ in all other cases with $q\ne t$. Write $[m]_z!=\prod_{i=1}^m(1+\cdots+z^{i-1})$. On vertices $1,\ldots,L$ take the graph $G$ with an edge $i<j$ whenever $l_j-l_i<c$, including equal lengths. For a proper colouring $\kappa$ by positive integers let $\mathrm{asc}(\kappa)$ count the edges $i<j$ with $\kappa(i)<\kappa(j)$. Define as in~\cite{SW}
\begin{equation}\label{8.3}
 X_G(X,z)=\sum_{\kappa\ {\rm proper}}z^{\mathrm{asc}(\kappa)}
                  \prod_{i=1}^L X_{\kappa(i)} .
\end{equation}
This is symmetric in $X$ since the upper neighbours form intervals with weakly increasing right endpoints. Write $\omega$ for the standard involution of symmetric functions.

We apply the generalized Shareshian--Wachs theorem of Kiem and Lee~\cite{Kiem}. It supplies the graded character of the partial flag variety, including the factorials for equal row lengths. Theorem~\ref{10} and the map~\eqref{6.9} identify the primitive spaces of this known representation with the multiplicity spaces for our Hamiltonian.

\begin{corollary}\label{18}
On the row fibre, with the action \eqref{8.1}, put
\begin{equation}\label{8.4}
 \mathcal D(X,z)=\frac{\omega X_G(X,z)}{\prod_d[m_d]_z!},
 \qquad \delta=\#\{(i,j): i<j,\ 0<l_j-l_i<c\}.
\end{equation}
Then $\ch P_k=[z^k](1-z)\mathcal D(X,z)$ for $0\le k\le\lfloor\delta/2\rfloor$. In particular
\begin{equation}\label{8.5}
 B_\pi(z)=\frac{[X_1\cdots X_L]X_G(X,z)}{\prod_d[m_d]_z!}.
\end{equation}
The longest chain has length $\delta+1$. For finite $c$ the Hamiltonian is scalar on this fibre if and only if successive distinct lengths differ by at least $c$.
\end{corollary}

\begin{proof}
The subspaces $K_{x,0}$ give a flag with $\dim K_{x,0}=\#\{i:l_i\le x\}$. The only extra equations for finite $c$ are $A K_{x,0}\subseteq K_{x+c-1,0}$. For infinite $c$ there are no extra equations. Refine the partial flag to a full flag $F_i$. The inverse image of $\Y_\pi$ is exactly the regular semisimple Hessenberg variety with
\begin{equation}\label{8.6}
 AF_i\subseteq F_{\nu(i)},\qquad \nu(i)=\max\{j:l_j-l_i<c\}.
\end{equation}
Indeed the right end is constant in a block of tied lengths, where the strongest equation is at the end of the block. The map forgetting the refinements is a product of relative complete flag bundles of ranks $m_d$.

The action on equivariant fixed point restrictions in \eqref{8.1} agrees with Tymoczko's dot action for these varieties~\cite{Kiem,BC,Dot}. Pullback simply repeats the value at a partial flag at each refinement and hence intertwines the actions. The flag bundle basis can be taken to consist of monomials in the successive tautological line classes. Each class is invariant under the dot action, since its restriction is the character of the corresponding coordinate line. Consequently the graded Frobenius characteristic for the full flags equals that for $\Y_\pi$ times $\prod_d[m_d]_z!$. The full flag characteristic is $\omega X_G$ by the theorem of Brosnan and Chow and of Guay-Paquet~\cite{BC,Guay} proving the Shareshian--Wachs conjecture~\cite{SW}. The generalized Hessenberg result of Kiem and Lee~\cite{Kiem} gives the same partial flag formula. Applying \eqref{8.2} gives the first assertion. This use of the chromatic theorem concerns the known character of the flag variety. The identification with the Macdonald operator follows from proposition~\ref{13} and \eqref{7.5}.

The squarefree coefficient of a Frobenius characteristic is its dimension and is unchanged by $\omega$. Alternatively the squarefree colourings are permutations. Sort the colours in decreasing order within each tie block. The number of external ascents stays fixed because vertices in that block have the same neighbours outside it. Summing over all internal orders restores the ascent enumerator of the complete graph on the block, namely $[m_d]_z!$. Each pair of unequal rows has a single connected difference, retained exactly for a gap smaller than $c$. The maximum is attained by putting the longer rows later. This proves \eqref{8.4}--\eqref{8.5} and the remaining assertions by theorem~\ref{9}.
\end{proof}

For lengths $0,1,2$ and $c>2$ the graph is complete. The polynomial is $1+2z+2z^2+z^3$ and the blocks have lengths $4,2$. At $c=2$ the graph is a path and the polynomial is $1+4z+z^2$, giving $3,1,1,1$. There is a further distinction between the three short chains. In this case \eqref{8.3} gives
\[
 X_G=(1+z+z^2)e_3+ze_2e_1,\qquad
 \ch P_0=s_{(3)},\qquad \ch P_1=s_{(3)}+s_{(2,1)} .
\]
Thus the length-three chain carries a trivial multiplicity space, and the length-one chains carry one trivial and one standard representation.

For $L$ distinct consecutive lengths starting at zero and $t=q^2$, the graph is a path on $L$ vertices. Formula~\eqref{8.5} gives the Eulerian polynomial, counting permutations by ascents. Its consecutive coefficient differences up to the middle count the Jordan chains of lengths $L,L-2,\ldots$. At irrational slope the same row lengths give $[L]_z!$ and the longest chain has length $1+\binom L2$.

\section{Fibres shared by several diagrams}

A common addable weight makes it possible to pass to a different joint fibre even when several arrays occur in the latter. Write $M(\Lambda)$ for the joint generalized eigenspace at equal weights belonging to a multiset $\Lambda$ of box weights. We use $\Gr_k(W)$ for the Grassmannian of rank-$k$ quotients of $W$ and $\QQ$ for its quotient bundle. The added weight may already occur in $\Lambda$. The assertion is a linear identification intertwining every moment, with no product decomposition of an underlying variety assumed.

\begin{theorem}\label{19}
Assume \eqref{1.2} at equal weights $U_i=1$. Suppose some tuple of multiset $\Lambda$ admits an addable box of weight $\xi$ in every layer. For $0\le k\le L$ let $\Lambda_k$ be obtained by adjoining $k$ copies of $\xi$. Then
\begin{equation}\label{9.1}
 M(\Lambda_k)\simeq M(\Lambda)\otimes H^*(\Gr_k(W),\C).
\end{equation}
The moment $H_j$ on the left acts on the right by
\begin{equation}\label{9.2}
 H_j|_{M(\Lambda)}\otimes 1+
 1\otimes \xi^j\sum_{\alpha\text{ a Chern root of }\QQ}(1+\alpha)^j ,
\end{equation}
where the second term acts by multiplication. The hypothesis requires just one tuple and no isolation.
\end{theorem}

\begin{proof}
List the sites of weight $\xi$ in the quadrant as $p_l=p_0+lv$, $l\ge0$, and extend the indexing to all $l\in\Z$. For this argument declare every point with a negative coordinate occupied. For a layer write $n$ for the first missing index on the line $p_l$, and $n_d^\pm$ for the first missing indices on $p_l\pm\ee_d$, $d=1,2$. All occupied index sets are initial intervals. The sum over layers of each threshold is the multiplicity on its line plus $L$ times the first index entering the quadrant. In particular the four neighbouring sums are fixed by the multiset away from $\xi$, including when an indexing starts before zero.

For each layer, comparison in the coordinate order gives
\begin{equation}\label{9.3}
 n_d^+\le n\le n_d^-,\qquad
 n_d^-\le n_e^++1\quad\text{if}\quad v\ge\ee_d+\ee_e .
\end{equation}
Indeed $p_{l+1}-\ee_d\ge p_l+\ee_e$ in the second inequality, so a missing site $p_l+\ee_e$ forces $p_{l+1}-\ee_d$ to be missing. In the given tuple $p_n$ is addable. Its predecessors are occupied, so \eqref{9.3} gives $n_d^-=n+1$ and $n_d^+=n$ for both directions. Denote the original total at $\xi$ by $N$. In any tuple of $\Lambda_k$, the minus sums are therefore $N+L$ and the plus sums $N$. Every applicable second inequality of \eqref{9.3} is an equality in each layer. These include both cross pairs and at least one equal pair since $\max(a,b)\ge2$. Thus both plus thresholds in a layer are the same integer $m$, and both minus thresholds are $m+1$. Here $m\ge0$ since at least one of the two plus lines is outside the quadrant at index $-1$.

It follows that $n=m$ or $m+1$. The box $p_m$ is respectively addable or removable. Exactly $k$ layers use the latter choice. Removing the $k$ boxes recovers a unique tuple of $\Lambda$ and every choice of $k$ layers is possible. In particular every base tuple has the required addable boxes. This proves the bijection of generic labels with pairs $(T,J)$, $T$ a base tuple and $J$ a $k$-subset of the layers.

Work over $R$ as in section~3. Use the operator on maps between consecutive degrees
\[
 \mathcal L(B)=\xi^{-1}(H B-B H)-B .
\]
For a monomial $\prod_{d=1}^k X_d^{l_d}$ apply in succession the operators $\mathcal L^{l_d}(U)$ for $d=1,\ldots,k$, and then project to $\Lambda_k$. Extend linearly in the polynomial. On generic eigenvectors this weights each path by the polynomial evaluated at the successive added weights divided by $\xi$ and decreased by one. A contributing path must add only boxes of closed-point weight $\xi$. It can use a layer at most once. After an addition at $p_m$ its neighbours in the two positive directions are still missing, so the next site $p_{m+1}$ cannot be added. For a symmetric polynomial $f$ apply the construction to
\begin{equation}\label{9.4}
 f(X_1,\ldots,X_k)\prod_{d=1}^k X_d^{d-1}.
\end{equation}
On $G_T$ the result is $\sum_{|J|=k} b_{T,J} f(\zz_J)G_{T,J}$, where $b_{T,J}$ is independent of $f$.

Take the reference order on $J$ to be increasing. In \eqref{3.1} each layer $i\in J$ then sees a simple pole from every $j>i$, since layer $j$ still has its addable corner of weight $\xi$. The ordinary coefficients are units. The ratio for an adjacent exchange in section~5 shows that summing over all orders inserts the factor
\begin{equation}\label{9.5}
 \sum_{\tau}\left(\prod_{d=1}^k z_{\tau(d)}^{d-1}\right)
 \prod_{\substack{i,j\in J,\ i<j\\\tau^{-1}(j)<\tau^{-1}(i)}}g(u_i/u_j),
\end{equation}
where $\tau$ ranges over the orderings of $J$. This is a unit times the Vandermonde on $J$. The factors $g$ are regular at the origin in $\zz$. On setting $z_i=z_j$, pair the orders by interchanging these two labels. Their exchange gives $g(1)=-1$, and the crossings of the intervening factors cancel by inversion. Thus every difference divides \eqref{9.5}. The lowest homogeneous term is the alternating determinant since each inversion contributes $-1$ at the origin. All poles internal to $J$ cancel. Up to a unit in $R$ this gives
\begin{equation}\label{9.6}
 b_{T,J}\doteq\prod_{\substack{i\in J,\ j\notin J\\ i<j}}(z_i-z_j)^{-1}.
\end{equation}

Use for $f$ the Schur polynomials indexed by partitions in the $k$ by $L-k$ box, a basis of equivariant cohomology of $\Gr_k(W)$ over $S$ by the Grassmannian formula~\cite{AFul}. The determinant of their restriction matrix $f(\zz_J)$ is, up to a nonzero constant,
\begin{equation}\label{9.7}
 \prod_{i<j}(z_i-z_j)^{\binom{L-2}{k-1}}\qquad (0<k<L).
\end{equation}
Indeed the matrix is invertible generically by localization. For each pair subtract rows differing by the exchange of just these two indices. This gives the indicated divisibility. The total degree is $\binom Lk k(L-k)/2$ by complementation of partitions, exhausting all factors. For $k=0,L$ the determinant is one.

The regular maps \eqref{9.4} now define a single $R$-linear map from the base summand tensored with the equivariant Grassmannian ring localized at $\mm$ to the target summand. Its determinant is a unit. In the generic monic bases one multiplies \eqref{9.7} by $\prod_J b_{T,J}$ for each $T$, and the exponents cancel by \eqref{9.6}. The monic basis determinants themselves are units by section~3. The action in \eqref{9.2} lifts equivariantly. On the generic line indexed by $(T,J)$ its eigenvalue is $h_j(T)+\xi^j\sum_{i\in J}(1+z_i)^j$, exactly the target eigenvalue. The generic intertwining identity holds over $R$ because both summands are free. Reducing the isomorphism proves both assertions.
\end{proof}

\begin{corollary}\label{20}
Let $P$ be the rectangle with $a+1$ columns and $b+1$ rows, and $\rho$ the result of deleting its southeast corner. Start with $m$ layers equal to $\rho$ and $L-m$ empty layers, and add $k$ copies of weight one to the multiset, $0\le m,k\le L$. For the resulting joint fibre the block formula \eqref{6.2} holds with
\begin{equation}\label{9.8}
 B(z)=\binom Lm\gb Lk,\qquad
 \gb Lk=\prod_{i=1}^k\frac{1-z^{L-k+i}}{1-z^i}.
\end{equation}
For $L\ge2$ the first degree with a shared multiset is $(a+1)(b+1)$. The unique shared fibre there has $L$ blocks of length $L$.
\end{corollary}

\begin{proof}
Write $\rho$ as the $a+1$ by $b+1$ rectangle with its corner $(a,b)$ removed. Two distinct sites with equal weight in that rectangle must differ by $v$, which is possible only for the origin and the removed corner. In $\rho$ all weights are therefore distinct. The weight $1$ occurs only at the origin and the highest exponent of $h$ is $ab$, attained at $(a,0)$. In any tuple with the original multiset there are at most $m$ nonempty layers. No layer can have a longer first row, and each contains the weight $h^{ab}$ at most once. Hence there are exactly $m$ nonempty layers, each with only one occurrence of weight one. They exclude the site $(a,b)$ and therefore all later sites on every line. Every box must be the first site on its line, so the nonempty layers equal $\rho$. This also covers $m=0$ by the empty multiset.

The base array is isolated and every nonempty pair difference is $\rho$, a connected diagram containing an $a$ by $b$ rectangle. By theorem~\ref{9} the base action of $H$ is scalar. Each layer can add weight one, at $(a,b)$ or at the origin. Apply theorem~\ref{19} and hard Lefschetz on the Grassmannian to obtain \eqref{9.8}. The number of different arrays equals the number of possible intersection sizes of an $m$-subset and a $k$-subset. In the intersection a layer becomes $P$, while outside the original subset an addition gives the single box.

A multiset shared by two arrays must involve a site beyond the first point of its line in at least one array. This forces a layer containing $(a,b)$, at a cost of at least $|P|$ boxes. At equality the tuple with such a site consists of one copy of $P$ and empty layers. It gives precisely the case $m=k=1$ in \eqref{9.8}, shared when $L\ge2$.
\end{proof}

At $t=q^2$, $L=3$, the first such fibre is in degree six. The three labels containing $(3,3)$ and the six containing $(3,2)$ and $(1)$ have the same multiset. Their joint space has dimension nine and the nullities of the first three powers of $H-C_1$ are $3,6,9$. In degree seven, keeping $m=1$ and taking $k=2$ gives the same block lengths.

\section{Consequences and examples}

\subsection{The longest two-layer chain}

The same maximum occurs for independent deformation parameters~\cite{ZDen,ZRes}. At rational slope some of the individual chains shorten. To attain the bound in every degree we choose a pair of diagrams for which all the required intervals remain balanced after projection.

\begin{corollary}\label{21}
For two equal spectral weights the largest Jordan block in degree $n$ has length $1+\lfloor\sqrt n\rfloor$ for every \eqref{1.2}.
\end{corollary}
\begin{proof}
Each balanced interval uses at least one right and one up step in each layer. The size of a diagram is the number of ordered pairs consisting of a right step followed by an up step. For every two balanced intervals in order, the first supplies a right step and the second an up step in each layer. This counts at least $2\binom e2$ pairs. Within each balanced interval the outer path starts with a right step and ends with an up step, giving another $e$ pairs. Thus $n\ge e^2$ and theorem~\ref{1} gives the upper bound.

Put $k=\lfloor\sqrt n\rfloor$ and take the two staircases $(k,k-1,\ldots,1)$ and $(k-1,\ldots,1)$. For $a\ge2$ append $n-k^2$ rows of length one to the larger staircase. The difference consists of $k$ separate strips of width one. The paths along a single box differ by $\E\V$ versus $\V\E$, with no interior projected meeting since $a\ne b$. Along the extended column of height $l$ they compare $\E\V^l$ with $\V^l\E$. An interior meeting would require $b$ to be a multiple of $a$, impossible. These give $k$ balanced intervals. For $a=1$ transpose the construction and interchange $a,b$. Degree zero is immediate.
\end{proof}

\subsection{Layer order and a symmetry of the degrees}

For a single box in layer $k$ of weight $U_k$, the two possible types of vanishing factor in \eqref{1.9} give
\begin{equation}\label{10.1}
 D(T)=\#\{j>k:U_j=U_k\}+\#\{i<k:U_i=qs\,U_k\}.
\end{equation}
For $(1,1,qs)$ the two labels of weight one have degrees $1,0$. Their values must agree modulo $z_1-z_2$ and there is a single block of length two. In the order $(1,qs,1)$ both generator degrees are one, so the linear nilpotent multiplier vanishes. The order of the spectral weights can therefore change the Jordan form even in degree one.

\begin{proposition}\label{22}
Reversing both the tuple and the order of the spectral weights changes $D(T)$ to $d_\T-D(T)$, where $d_\T$ depends only on the fibre and the list of weights. In particular for equal weights the generator degrees are symmetric about $d_\T/2$.
\end{proposition}
\begin{proof}
Use the group ring of $\C^\times$, writing the group elements as monomials and the bar for inversion. Put $F=\sum_{i,p\in\lambda^i} U_i\chi_p$ and $W=\sum_i U_i$ in this ring. Sum the weight identity of \eqref{5.6} over all ordered pairs of layers with their weight ratios. The coefficient of the identity in
\begin{equation}\label{10.2}
 qs F\overline W+W\overline F-(1-q)(1-s)F\overline F
\end{equation}
counts all vanishing factors. A self-pair has none. After the factor $qs$ in \eqref{5.6}, its two hook monomials are $q^{A+1}t^{L'}$ and $q^{-A}t^{-L'-1}$ with arm $A$ and leg $L'$ nonnegative. The first is strictly below one and the second strictly above one. Each remaining factor is counted in exactly one of the two orders. The coefficient depends only on the given multiset and weights. Reversing the layers interchanges the two orders and proves the assertion.
\end{proof}

\subsection{Eighteen labels in degree eight}

Take $a=2,b=1$, three spectral weights equal to one, and projected box exponents
\[
 -2,-1,0,0,0,1,1,2 .
\]
The labels are all permutations of
\[
 (\emp,(2),(3,3)),\qquad ((1),(2),(3,2)),\qquad
 ((1),(3),(2,2)).
\]
Indeed every layer has at most two rows and width at most three by the extreme exponents. A layer containing $(2,1)$ in zero-based coordinates is the full two-row rectangle. Without that box the three zeros must be separate origins. The two occurrences of exponent one then require two first rows of width at least two. The unique second row has width two and can sit below either of them.

Each pair cube has at most one sign. Join labels along these signs. Cyclic permutation of the layers gives three copies of
\begin{equation}\label{10.3}
 \begin{array}{lll}
 A=((1),(2),(3,2)),&
 U=(\emp,(2),(3,3)),&
 V=((1),(3),(2,2)),\\
 B=((2),(1),(3,2)),&
 U'=((2),\emp,(3,3)),&
 V'=((3),(1),(2,2)).
 \end{array}
\end{equation}
The edge $AU$ exchanges a box of exponent zero between the origin and $(2,1)$ in layers one and three. All five edges are shown in figure~\ref{fig:2}. Put $x=z_1-z_3$, $y=z_2-z_3$. We may suppress $z_3$ since \eqref{1.10} uses only differences and the change adds $C_1z_3$ to $\ell$, zero on reduction. In the order $A,B,U,V,U',V'$ the triples of exponents $(m_{12},m_{13},m_{23})$ in \eqref{1.10} are $(0,1,1)$ at the first two vertices and $(1,1,1)$ at the other four. Thus the total shift varies within one component.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node (U) at (-3.8,.80) {$U$};
 \node (V) at (-3.8,-.80) {$V$};
 \node (A) at (-1.2,0) {$A$};
 \node (B) at (1.2,0) {$B$};
 \node (UP) at (3.8,.80) {$U'$};
 \node (VP) at (3.8,-.80) {$V'$};
 \draw (U)--node[above] {$x$} (A)--node[below] {$y$} (V);
 \draw (A)--node[above] {$x-y$} (B);
 \draw (UP)--node[above] {$y$} (B)--node[below] {$x$} (VP);
\end{tikzpicture}
\caption{One component after division by $xy$. Edge labels divide differences of values. Each leaf carries a further factor $x-y$.}
\label{fig:2}
\end{figure}

After removing $xy$ the six values are
\begin{equation}\label{10.4}
 c,\quad c',\quad (x-y)u,\quad (x-y)v,\quad (x-y)u',\quad (x-y)v'.
\end{equation}
The four outer congruences are equivalent to
\[
 c=xv-yu+xyw,\qquad c'=xu'-yv'+xyw' .
\]
The central congruence requires $x-y\mid c-c'$. In original degree three $u,v,u',v'$ are constants, $w=w'=0$, and $u'=v-u+v'$. In degree four put $v-u-u'+v'=\alpha x+\beta y$. The remaining condition is $\alpha+\beta+w-w'=0$. Modulo products of $x,y$ with the preceding degree, $\alpha,\beta,w$ are free coordinates. Indeed their common kernel has $w=w'=0$ and $u'=v-u+v'$ as a polynomial identity. This accounts for all six dimensions.

The linear multiplier on $A,B$ is $x+(1+h)y,(1+h)x+y$. On $U,V$ it is $(1+h)y,x+(1+h+h^2)y$, and on $U',V'$ interchange $x,y$ in these last two values. In the indicated coordinates the map from degree three to four is therefore
\begin{equation}\label{10.5}
 \begin{pmatrix}\alpha\\ \beta\\ w\end{pmatrix}=
 \begin{pmatrix}
  1+h&-h&h^2\\
  -1-h&1+h+h^2&1\\
  -1&-h^2&0
 \end{pmatrix}
 \begin{pmatrix}u\\v\\v'\end{pmatrix},\qquad
 \det=h(1+h)^2(1+h^2).
\end{equation}
Hence the three components give nine blocks of length two for every $0<h<1$.

\section{Conclusion}

An independent exchange of boundary paths gives one square-zero generator. The endpoint constraint on the remaining exchanges gives the binomial multiplicity in theorem~\ref{1}. Lemma~\ref{7} explains the cancellation of the Pieri poles, and \eqref{5.4} makes the pairwise normalizations compatible.

For $L\ge2$ at equal weights, the first rectangle changes the blocks in degree $ab$. The first shared fibre occurs in degree $(a+1)(b+1)$. On every isolated fibre, \eqref{6.8} reduces the moment action to multiplication on the variety \eqref{6.3}. For single rows this identifies the action on the chains with the primitive part of the known Hessenberg representation~\cite{Kiem}. For a shared fibre satisfying the common addability condition, theorem~\ref{19} instead gives the separate contribution of the Grassmannian to each moment.

For equal weights, proposition~\ref{22} gives a symmetric degree distribution. Is
$\ell^{d_\T-2j}:V_j\to V_{d_\T-j}$ always an isomorphism for $2j\le d_\T$? This holds for two layers, for isolated arrays by \eqref{6.12} and hard Lefschetz, and in \eqref{10.5}. For arbitrary shared fibres the ranks in theorem~\ref{2} determine the blocks without this assumption.

\end{document}